\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\kbar}{\bar{k}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\lead}{\operatorname{lead}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\PGaL}{\mathrm{P\Gamma L}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Alt}{\operatorname{Alt}}
\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{cyrletters}{U}{wncy}{m}{n}
\DeclareMathSymbol{\Sha}{\mathalpha}{cyrletters}{"58}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}

\begin{document}

\title[The Grunwald problem for $A_6$ over $\Q$]{The Grunwald problem for $\texorpdfstring{\boldsymbol{A_6}}{A6}$ over the rationals}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{December 8, 2026}
\hypersetup{pdftitle={The Grunwald problem for A6 over the rationals},pdfauthor={Manvir Jaswal},pdfkeywords={Grunwald problem, weak approximation, homogeneous spaces, alternating group, sextic polynomials, Galois cohomology}}

\begin{abstract}
We show that for every finite set $S$ of places of $\Q$, the places $2$, $3$, $5$ and $\infty$ included, any Galois extensions $L_v/\Q_v$, $v\in S$, with groups embedded in $A_6$ up to conjugation, are the completions of one $A_6$-extension of $\Q$, compatibly with the embeddings. All but the totally real cases, which prescribe the trivial extension at the real place, already follow from Scavia's rationality theorem for a quadric threefold modulo $A_6$. More generally, for every form $F$ of $A_6$ over $\Q$ whose outer Galois action takes values in $S_6/A_6$, the restriction map $H^1(\Q,F)\to\prod_{v\in S}H^1(\Q_v,F)$ is surjective for every finite $S$; equivalently, $\SL_m/F$ has weak approximation. The proof specialises one explicit family of sextic polynomials in three parameters, whose locus of discriminant $n$ times a square is a rational threefold for every $n$. It shows place by place that every sextic \'etale algebra over $\Q_v$ is a fibre of the family, except possibly one sextic field over $\Q_3$, which is reached through the outer automorphism of $S_6$. We also show that over every number field $k$ a homogeneous space of $\SL_m$ with geometric stabiliser $A_6$ has a $k$-point if and only if it has one at every real place.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

Let $G$ be a finite group and $k$ a number field. The Grunwald problem asks which finite families of local Galois extensions $L^{(v)}/k_v$, given at the places $v$ of a finite set $S$, each with an embedding of $\Gal(L^{(v)}/k_v)$ in $G$ up to conjugation, are the completions of one Galois extension of $k$ with group $G$. For $G$ abelian and $S$ free of places above $2$ the answer is \emph{all of them}, by the theorem of Grunwald and Wang \cite{Wang50}; Wang's example \cite{Wang48}, $G=\Z/8\Z$ over $\Q$ with $2\in S$, shows that the places dividing $|G|$ can obstruct. Embedding $G$ in $\SL_m$ and putting $X=\SL_m/G$, the Grunwald problem for $(G,k)$ at every finite $S$ is equivalent to weak approximation on $X$, and the same holds with $G$ replaced by a twisted form of $G$, a finite $k$-group scheme $F$ with $F(\kbar)\cong G$ \cite[\S1.2]{Harari07}, \cite[Prop.~2.4]{DLAN17}: then the question is whether the restriction map
\begin{equation}\label{eq:W}
H^1(k,F)\longrightarrow \prod_{v\in S}H^1(k_v,F)
\end{equation}
is onto for every finite set $S$ of places of $k$.

Weak approximation on $\SL_m/G$, up to the Brauer--Manin obstruction, is known for abelian groups (Borovoi \cite{Bor96}), for split extensions of groups with this property by abelian groups (Harari \cite{Harari07}), for supersolvable groups (Harpaz and Wittenberg \cite{HW20}), for all solvable groups (Demeio \cite[Thm.~1.1]{Demeio}), and, among non-solvable groups, for the symmetric groups, for $A_5$ by Maeda's theorem \cite{Maeda89}, for $\PSL_2(\F_7)$, and for groups with a generic polynomial. Boughattas and Neftin survey the earlier of these results in \cite[\S1]{BN}, add families of extensions by products of symmetric groups $S_m$, $m\ne2,6$, and of copies of $A_5$ (independently, for a kernel $S_m$ with $m\ne6$ or $A_5$ and a supersolvable quotient, Harpaz and Wittenberg \cite[Cor.~4.13]{HW24}), and list $A_6$ as the smallest simple group for which this property was not known \cite[Table~6.1]{BN}. For a group that is a regular Galois group over $\Q$, such as $A_6$, Dèbes and Ghazi solved the Grunwald problems with unramified local extensions at sufficiently large primes \cite[Cor.~1.5]{DG12}.

Scavia has proved that $\SL_m/A_6$ is stably rational over every field in which $2$ and $-3$ are non-zero squares \cite[Thm.~1.1]{Scavia}, so that over a number field containing $\sqrt2$ and $\sqrt{-3}$ the group $A_6$ has this property \cite[Cor.~1.3]{Scavia}. His Theorem~1.4, that the quotient by $A_6$ of the quadric threefold $\sum x_i=\sum x_i^2=0$ in $\mathbb P^5$, on which $A_6$ permutes the coordinates, is rational over every field of characteristic other than $2$ and $3$, already gives, by specialisation, every Grunwald problem for $A_6$ over a number field except those that prescribe the trivial extension at a real place; over $\Q$ these are the problems that ask for a totally real $A_6$-extension, and over a field with no real place there are none (\cref{prop:scavia}).

The quadric has no real point. One-parameter families cannot help in general: by König, Legrand and Neftin \cite[Thm.~6.2]{KLN19}, in the form of \cite[Prop.~B.2]{KN}, for any finitely many $A_6$-extensions of $\Q(t)$ there is a set of primes of positive density at which none of their specialisations has local Galois group $C_2\times C_2$ or $C_3\times C_3$, and $A_6$ contains both. Two parameters suffice locally away from finitely many primes: for every finite group, König and Neftin give one extension of a function field of transcendence degree $2$ that specialises to every local extension at all but finitely many primes \cite[Main Thm.]{KN}.

\subsection*{Results}

\begin{theorem}\label{thm:wa}
\begin{enumerate}
\item Every Grunwald problem for $A_6$ over $\Q$, at any finite set $S$ of places, is solved by an $A_6$-extension of $\Q$. That is, for all classes $c_v\in H^1(\Q_v,A_6)$, $v\in S$, there is an $A_6$-extension of $\Q$ whose class $c\in H^1(\Q,A_6)$ satisfies $c|_{\Q_v}=c_v$ for every $v\in S$.
\item Let $F$ be a form of $A_6$ over $\Q$ whose outer action $\Gamma_\Q\to\Out(A_6)$ takes values in the subgroup $S_6/A_6$ of order~$2$. For every finite set $S$ of places of $\Q$ and all classes $c_v\in H^1(\Q_v,F)$, $v\in S$, there is $c\in H^1(\Q,F)$ whose restriction to $\Q_v$ is $c_v$ for every $v\in S$. If $n\in\Q^\times$ is not a square and $F=F_n$ is the form on which $\Gamma_\Q$ acts through the character of $\Q(\sqrt n)$ by conjugation with the transposition $(12)$, then $c$ can be taken to correspond to an $S_6$-extension of $\Q$ containing $\Q(\sqrt n)$.
\end{enumerate}
\end{theorem}

We say that the forms in (b) are of \emph{$S_6$ type}; each is an inner twist of one of the $F_n$ (\cref{def:Fn,lem:forms}), and the constant group $A_6$ is $F_1$. When $S=\{\infty\}$, \cref{thm:wa} for $F_n$ is a case of \cite[Thm.~4.1]{HNLA}, as $\Gamma_\Q$ acts on $F_n$ through $\Gal(\Q(\sqrt n)/\Q)$. A homogeneous space $Y$ of $\SL_{m,\Q}$ whose geometric stabiliser is isomorphic to $A_6$ has an \emph{outer action} $\kappa_Y\colon\Gamma_\Q\to\Out(A_6)$ (the lien of $Y$), through which $\Gamma_\Q$ acts on the stabiliser of a geometric point up to inner automorphisms (\cref{sec:hasse}); for $Y=\SL_m/F$ it is the outer action of $F$. For homogeneous spaces with no rational point given, \cref{thm:wa} gives the following (\cref{sec:proofwa}).

\begin{corollary}\label{cor:hs}
Let $Y$ be a homogeneous space of $\SL_{m,\Q}$ whose geometric stabiliser is isomorphic to $A_6$ and whose outer action takes values in $S_6/A_6$. Then $Y(\Q)\ne\emptyset$, and $Y$ has weak approximation.
\end{corollary}

The part of \cref{thm:wa} that does not already follow from Scavia's work (\cref{prop:scavia,rem:Fn}) consists of the totally real problems: for $F=A_6$, those with $\infty\in S$ and $c_\infty$ trivial, and for $F_n$ with $n>0$, those that prescribe the class of $\R^6$ at the real place. In such a problem one rational point must serve every place of $S$ at once; so these problems need a family whose fibres include $\R^6$ and reach every local algebra at every place of $S$, which \cref{thm:local} gives.

\cref{thm:wa} comes from one family. Let $N_{d,w}(x)\in\Z[d,w][x]$ be the sextic polynomial printed in \eqref{eq:N}, and for $b=(d,w,s)$ put
\begin{equation}\label{eq:family}
g_b(x)=N_{d,w}(x)-s\,(x^2-d)^3 .
\end{equation}
Call $b$ \emph{admissible} if $g_b$ is separable of degree $6$ and four explicit polynomials $A,B,E,\Delta$ in $(d,w)$, given in \eqref{eq:ABED}, do not vanish at $(d,w)$. The \emph{twin} of a sextic étale algebra is its image under the outer automorphism of $S_6$ (\cref{def:twin}).

\begin{theorem}\label{thm:local}
\begin{enumerate}
\item Let $v\ne3$ be a place of $\Q$. Every sextic étale algebra over $\Q_v$ is isomorphic to $\Q_v[x]/(g_b)$ for some admissible $b\in\Q_v^3$.
\item All sextic étale algebras over $\Q_3$ except at most one are isomorphic to $\Q_3[x]/(g_b)$ for some admissible $b\in\Q_3^3$, and the exception, if any, is the twin of such an algebra.
\end{enumerate}
\end{theorem}

For general $(d,w)$ the rational function $N_{d,w}(x)/(x^2-d)^3$ has degree $6$ and five branch points, of ramification types $(3,3)$ over $\infty$, $(3)$ over $0$, $(2,2)$, $(2)$ and $(2)$; one of the two simple critical points is $x=\infty$, so its branch value, the leading coefficient of $N_{d,w}$, is a rational function of $(d,w)$. This is what makes the base rational: the discriminant of $g_b$ in $x$ is a square times $(s-N_6)(r_1s+r_0)$ with $N_6$, $r_0$, $r_1$ polynomials in $(d,w)$ (\cref{prop:disc}), so for every $n\in\Q^\times$ the double cover $n y^2=\disc_x g_b$ is a conic bundle over the $(d,w)$-plane with a rational section, and is a rational threefold (\cref{lem:base}). The orderings of the roots of $g_b$ with a prescribed Vandermonde product form an $F_n$-torsor over it, whose local images are read off \cref{thm:local}; specialising at a rational point close to given local points proves \cref{thm:wa}. For $F=A_6$ only the algebras with square discriminant are used, and over $\Q_3$ these are all fibre algebras; the field $L_0$ of \cref{prop:three}, which the argument reaches only as the twin of a fibre algebra, has discriminant in $-1\cdot\Q_3^{\times2}$. For $F_n$ with $n$ in that class the place $3$ may need the outer automorphism of $S_6$, and one place is all that the argument can afford (\cref{lem:onetwin}).

The proof of \cref{thm:local} at a prime $p\ge11$ is tame: a sextic étale algebra over $\Q_p$ is a pair $(\sigma,\tau)$ of permutations with $\tau\sigma\tau^{-1}=\sigma^p$. For each conjugacy class of the inertia generator $\sigma$ we find a chart of the parameter space, near a place where branch points of $N_{d,w}/(x^2-d)^3$ meet, on which the fibre algebra can be read off a Newton polygon (\cref{sec:clusters,sec:large}). For square discriminant, four of the six classes of even $\sigma$ (\cref{subsec:types}) need no count of points; five of the charts (\cref{tab:plan}) need a point of a curve over $\F_p$ with a prescribed Frobenius class, which the Hasse--Weil bound provides from thresholds between $173$ and $10831$; so for $p\ge10831$ every sextic étale algebra over $\Qp$ is a fibre algebra (\cref{cor:large}). Below the thresholds, and at $2$, $5$, $7$ and $\infty$, every algebra is the fibre algebra at an explicit rational point, and so is every algebra over $\Q_3$ but one, which is the twin of a fibre algebra (\cref{sec:small}).

The last result is a Hasse principle in which only the real places can obstruct, and it holds over every number field.

\begin{theorem}\label{thm:hasse}
Let $k$ be a number field and $m\ge1$. A homogeneous space of $\SL_{m,k}$ whose geometric stabiliser is isomorphic to $A_6$ has a $k$-point if and only if it has a point at every real place of $k$.
\end{theorem}

In terms of Galois cohomology (\cref{sec:hasse}): a homogeneous space $Y$ as in \cref{thm:hasse} has an outer action $\kappa_Y\colon\Gamma_k\to\Out(A_6)\cong C_2\times C_2$, and, by Springer's theory of non-abelian $H^2$ \cite{Springer66}, $Y(k)\ne\emptyset$ if and only if $\kappa_Y$ lifts to a homomorphism $\Gamma_k\to\Aut(A_6)$. For $A_n$ with $n=5$ or $n\ge7$ the map $\Aut(A_n)\to\Out(A_n)$ has a section, so such a lift always exists, and a homogeneous space of $\SL_m$ with geometric stabiliser $A_n$ has a rational point over every perfect field, by a theorem of Lucchini Arteche \cite[Thm.~1]{LA22}. For $A_6$ there is no section: the three subgroups of index~$2$ of $\Aut(A_6)$ containing $A_6$ are $S_6$, $\PGL_2(\F_9)$ and the Mathieu group $M_{10}$, and the coset of $A_6$ in $M_{10}$ contains no involution, so a complex conjugation mapped to the class of $M_{10}$ obstructs a lift (\cref{lem:involutions,lem:real}), as in Lucchini Arteche's example over $\R$ of a homogeneous space with stabiliser $A_6$ and no point \cite[Remark~6]{LA22}. We show that over a number field this is the only obstruction, and that a lift can then be found in a Sylow $2$-subgroup of $\Aut(A_6)$ (\cref{thm:lift}). The proof uses local and Poitou--Tate duality for a cyclic module of order~$4$; it gives no bound on the ramification of the lift. With \cite[Thm.~4.1]{HNLA}, \cref{thm:lift} also gives weak approximation at the real places for every form of $A_6$ over every number field (\cref{cor:real}).

\subsection*{What is open} Over a number field other than $\Q$ with a real place, the Grunwald problems for $A_6$ that prescribe the trivial extension at a real place, and those for $F_n$ that prescribe the class of $\R^6$ at a real place where $n>0$, are open in general, since \cref{thm:local} concerns the completions of $\Q$. Weak approximation for the forms of $A_6$ over $\Q$ whose outer action meets the classes of $\PGL_2(\F_9)$ or $M_{10}$ is open at the finite places: the outer automorphisms of these types exchange the two actions of $A_6$ on six letters (\cref{rem:index6}), so neither the family of this paper nor Scavia's quadric carries such a form, one-parameter families miss the local classes $C_2\times C_2$ and $C_3\times C_3$ at a positive density of primes \cite[Prop.~B.2]{KN}, and we know of no family with rational base and full local images for them.

\subsection*{Plan} \cref{sec:forms} sets up the forms $F_n$, their torsors, twins and specialisation, and deduces \cref{prop:scavia} from Scavia's theorem. \cref{sec:family} defines the family and proves that its base is rational, and \cref{sec:proofwa} deduces \cref{thm:wa} and \cref{cor:hs} from \cref{thm:local}. \cref{sec:clusters} gives the local tools and the list of tame sextic algebras, \cref{sec:large} the charts that treat all large primes, and \cref{sec:small} the remaining places and the proof of \cref{thm:local}. \cref{sec:hasse} proves \cref{thm:hasse} and uses only the notation of \cref{sec:forms} up to \cref{def:Fn}.

\subsection*{Computations} The lists of local fields, the counts and the identification of the fibre algebras at the points of \cref{sec:small} were computed with PARI/GP \cite{PARI}, and the identities between explicit polynomials with SymPy \cite{SymPy} and PARI/GP; all of them are exact. Programs, lists of points and their outputs are deposited at \cite{Record}.

\section{Forms of \texorpdfstring{$A_6$}{A6}, their torsors, and twins}\label{sec:forms}

Throughout, $k$ is a field of characteristic $0$, $\kbar$ an algebraic closure and $\Gamma_k=\Gal(\kbar/k)$. For $a\in k^\times$ let $\chi_a\colon\Gamma_k\to\{\pm1\}$ be the character of $k(\sqrt a)$, defined by $\gamma(\sqrt a)=\chi_a(\gamma)\sqrt a$; we also read $\chi_a$ as an element of $H^1(k,\Z/2)$ when that is convenient.

\subsection{The automorphisms of \texorpdfstring{$A_6$}{A6}} We use $A_6\cong\PSL_2(\F_9)$ and $\Aut(A_6)\cong\PGaL_2(\F_9)$, a group of order $1440$ with $\Out(A_6)\cong C_2\times C_2$; the three subgroups of index $2$ of $\Aut(A_6)$ containing $A_6$ are $S_6\cong\mathrm{P\Sigma L}_2(\F_9)$, $\PGL_2(\F_9)$ and $M_{10}$ \cite[p.~4]{ATLAS}, \cite{ATLASv3}. We write $[S_6]$, $[\PGL_2(\F_9)]$ and $[M_{10}]$ for the corresponding elements of order $2$ of $\Out(A_6)$. The group $S_6$ acts on $A_6$ by conjugation, and this identifies $S_6$ with the subgroup of $\Aut(A_6)$ over $\{1,[S_6]\}$.

A \emph{form} of $A_6$ over $k$ is a finite $k$-group scheme $F$ with $F(\kbar)\cong A_6$; it is given by a continuous homomorphism $\psi\colon\Gamma_k\to\Aut(A_6)$, through which $\Gamma_k$ acts on $A_6$, and its \emph{outer action} is $\psi$ followed by $\Aut(A_6)\to\Out(A_6)$. The form is of \emph{$S_6$ type} if the outer action takes values in $\{1,[S_6]\}$.

\begin{definition}\label{def:Fn}
For $n\in k^\times$ write $\chi_n=(-1)^{\epsilon_n}$ with $\epsilon_n\colon\Gamma_k\to\{0,1\}$. The form $F_n$ is $A_6$ with $\Gamma_k$ acting by $\gamma\cdot a=(12)^{\epsilon_n(\gamma)}\,a\,(12)^{-\epsilon_n(\gamma)}$. It depends only on the class of $n$ in $k^\times/k^{\times2}$, and $F_1$ is the constant group $A_6$. Let $\Hom_n(k)$ be the set of continuous homomorphisms $\varphi\colon\Gamma_k\to S_6$ with $\sgn\circ\varphi=\chi_n$.
\end{definition}

A homomorphism $\Gamma_k\to S_6$ up to conjugation is the same as a sextic étale $k$-algebra $L$: the algebra corresponds to the action of $\Gamma_k$ on the six-element set $\Hom_k(L,\kbar)$. Under this correspondence $\sgn\circ\varphi$ is the character of $k(\sqrt{\disc L})$, and the centraliser of $\varphi(\Gamma_k)$ in $S_6$ is $\Aut_k(L)$.

\begin{lemma}\label{lem:forms}
Let $n\in k^\times$.
\begin{enumerate}
\item The map $c\mapsto\varphi_c$, $\varphi_c(\gamma)=c(\gamma)\,(12)^{\epsilon_n(\gamma)}$, is a bijection from the $1$-cocycles of $\Gamma_k$ with values in $F_n$ onto $\Hom_n(k)$, and two cocycles are cohomologous if and only if their images are conjugate under $A_6$. Hence $H^1(k,F_n)=\Hom_n(k)/A_6$, compatibly with restriction to any extension of $k$.
\item The set $\Hom_n(k)/S_6$ is the set of isomorphism classes of sextic étale $k$-algebras $L$ with $\disc L\in n\,k^{\times2}$, and the map $\pi_n\colon H^1(k,F_n)\to\Hom_n(k)/S_6$ is onto. Its fibre over $L$ has one element if some automorphism of $L$ acts on $\Hom_k(L,\kbar)$ by an odd permutation, and two elements otherwise.
\item Every form of $A_6$ over $k$ whose outer action is $\chi_n$ followed by the inclusion of $\{1,[S_6]\}$ in $\Out(A_6)$ is $A_6^{\varphi_0}$, the group $A_6$ with $\Gamma_k$ acting by $\gamma\cdot a=\varphi_0(\gamma)a\varphi_0(\gamma)^{-1}$, for some $\varphi_0\in\Hom_n(k)$; and $c'\mapsto c'\cdot\varphi_0$ identifies $H^1(k,A_6^{\varphi_0})$ with $\Hom_n(k)/A_6$, compatibly with restriction. In particular every form of $S_6$ type is an inner twist of some $F_n$, and has the same sets $H^1(k',\,\cdot\,)$ and the same restriction maps as $F_n$, for every extension $k'$ of $k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The cocycle rule is $c(\gamma\delta)=c(\gamma)\,(12)^{\epsilon_n(\gamma)}c(\delta)(12)^{-\epsilon_n(\gamma)}$; multiplying on the right by $(12)^{\epsilon_n(\gamma\delta)}=(12)^{\epsilon_n(\gamma)}(12)^{\epsilon_n(\delta)}$ turns it into $\varphi_c(\gamma\delta)=\varphi_c(\gamma)\varphi_c(\delta)$, and the steps reverse. Since $c$ takes values in $A_6$, $\sgn\circ\varphi_c=\chi_n$; conversely $c=\varphi\cdot(12)^{-\epsilon_n}$ takes values in $A_6$ when $\varphi\in\Hom_n(k)$. A cocycle cohomologous to $c$ is $\gamma\mapsto a^{-1}c(\gamma)\,(12)^{\epsilon_n(\gamma)}a\,(12)^{-\epsilon_n(\gamma)}$ with $a\in A_6$, and its image is $a^{-1}\varphi_ca$. Restriction to $\Gamma_{k'}$ restricts $\epsilon_n$ and $\varphi_c$ together.
(b) The $S_6$-orbit of $\varphi$ is the union of $[S_6:A_6\,C(\varphi)]$ orbits of $A_6$, where $C(\varphi)\cong\Aut_k(L)$ is the centraliser of the image.
(c) A form with this outer action is given by $\psi\colon\Gamma_k\to\Aut(A_6)$ with values over $\{1,[S_6]\}$, that is, with values in $S_6$, and $\sgn\circ\psi=\chi_n$. The computation of (a) with $\varphi_0(\gamma)$ in place of $(12)^{\epsilon_n(\gamma)}$ gives the identification.
\end{proof}

\begin{remark}\label{rem:index6}
The subgroups of index $6$ of $A_6$ are isomorphic to $A_5$ and form two conjugacy classes \cite[p.~4]{ATLAS}, the point stabilisers of the two actions of $A_6$ on six letters. An automorphism of $A_6$ not induced by $S_6$ exchanges the two classes of $A_5$, since one that preserves the class of a point stabiliser $H$ permutes $A_6/H$ compatibly with $A_6$, and so is conjugation by an element of the normaliser $S_6$ of $A_6$ in $\Sym(A_6/H)$. If the outer action of a form $F$ meets $[\PGL_2(\F_9)]$ or $[M_{10}]$, some element of $\Gamma_k$ acts on $F(\kbar)$ by such an automorphism, so neither class of subgroups of index $6$ is Galois-stable, and the description of $F$-torsors by sextic étale algebras used here is not available.
\end{remark}

\subsection{The outer automorphism of \texorpdfstring{$S_6$}{S6} and twin algebras}
Let $X$ be a set of six elements. A \emph{syntheme} of $X$ is a partition of $X$ into three pairs, and a \emph{synthematic total} is a set of five synthemes in which each of the fifteen pairs of elements of $X$ occurs exactly once. There are six totals, and $\Sym(X)$ permutes the set $T(X)$ of totals. Identifying $X$ and $T(X)$ with $\{1,\dots,6\}$, this action is an automorphism $\theta$ of $S_6$ that is not inner; $\theta$ exchanges the cycle types $2\cdot1^4\leftrightarrow2^3$, $3\cdot1^3\leftrightarrow3^2$ and $6\leftrightarrow3\cdot2\cdot1$ and preserves the other cycle types. Every automorphism of $S_6$ that is not inner is $\theta$ up to an inner automorphism, and $\theta^2$ is inner. Since $A_6$ is the only subgroup of index $2$ of $S_6$, $\theta(A_6)=A_6$ and $\sgn\circ\theta=\sgn$.

\begin{definition}\label{def:twin}
The \emph{twin} $L^\theta$ of a sextic étale $k$-algebra $L$ is the sextic étale $k$-algebra whose set of $\kbar$-points is the $\Gamma_k$-set $T(\Hom_k(L,\kbar))$ of synthematic totals of $\Hom_k(L,\kbar)$.
\end{definition}

Twin algebras were introduced by Roberts \cite{Roberts98}. If $L$ corresponds to $\varphi\colon\Gamma_k\to S_6$, then $L^\theta$ corresponds to $\theta\circ\varphi$. So $L^\theta$ has the same discriminant class as $L$, $(L^\theta)^\theta\cong L$, and $(L\otimes_kk')^\theta\cong L^\theta\otimes_kk'$ for every extension $k'$. For $\varphi\in\Hom_n(k)$ we have $\theta\circ\varphi\in\Hom_n(k)$ and $\theta\circ(a^{-1}\varphi a)=\theta(a)^{-1}(\theta\circ\varphi)\theta(a)$ with $\theta(a)\in A_6$ for $a\in A_6$. Hence, by \cref{lem:forms}~(a), $\varphi\mapsto\theta\circ\varphi$ induces a bijection
\[
\theta_*\colon H^1(k,F_n)\longrightarrow H^1(k,F_n),
\]
compatible with restriction to extensions of $k$, with $\pi_n\circ\theta_*=(\,\cdot\,)^\theta\circ\pi_n$; consequently $\theta_*(\pi_n^{-1}(J))=\pi_n^{-1}(J^\theta)$ for every set $J$ of algebras of discriminant class $n$, where $J^\theta$ is the set of twins of the members of $J$.

\subsection{The torsor of a family of sextic polynomials}
Let $\mathcal M$ be a smooth $\Q$-variety and $g\in\mathcal O(\mathcal M)[x]$ a polynomial of degree $6$ in $x$ whose leading coefficient $\ell=\lead_xg$ and discriminant $D=\disc_xg$ are invertible on $\mathcal M$. For $b\in\mathcal M(k)$ write $g_b$ for the specialised polynomial. Fix $n\in\Q^\times$ and a square root $\sqrt n\in\Qbar$, and let $X_n\to\mathcal M$ be the double cover $ny^2=D$. For every field $k\supseteq\Q$ that occurs we fix an embedding $\Qbar\subset\kbar$, for $k=\Q_v$ an embedding $\Qbar\subset\Qbar_v$, so that $\sqrt n\in\kbar$. For an ordering $o=(x_1,\dots,x_6)$ of the roots of $g_b$ in $\kbar$ put
\[
V(o)=\ell(b)^5\prod_{i<j}(x_i-x_j),\qquad\text{so that}\qquad V(o)^2=D(b),\quad V(o\cdot s)=\sgn(s)\,V(o)\ \ (s\in S_6),
\]
where $S_6$ acts on orderings by permuting positions.

\begin{lemma}\label{lem:torsor}
For a point $z=(b,y)\in X_n(k)$ let $T_z$ be the set of orderings $o$ of the roots of $g_b$ with $V(o)=y\sqrt n$, with $A_6$ acting by permuting positions and $\gamma\in\Gamma_k$ acting by $\gamma\ast(x_1,\dots,x_6)=(\gamma x_1,\dots,\gamma x_6)$ followed by the exchange of the positions $1$ and $2$ if $\epsilon_n(\gamma)=1$.
\begin{enumerate}
\item $T_z$ is an $F_n$-torsor over $k$, and these are the fibres of an $F_n$-torsor $T_n\to X_n$ over $\Q$.
\item The class of $T_z$ in $H^1(k,F_n)=\Hom_n(k)/A_6$ is the class of $\varphi_o$ for any $o\in T_z$, where $\gamma o=o\cdot\varphi_o(\gamma)$ for the plain action of $\gamma$ on the entries; and $\pi_n[T_z]$ is the algebra $k[x]/(g_b)$.
\item The classes of $T_{(b,y)}$ and $T_{(b,-y)}$ are the elements of the fibre of $\pi_n$ over $k[x]/(g_b)$ (they coincide when that fibre has one element).
\item For every place $v$ of $\Q$, the set $I_v(T_n)=\{[T_z]:z\in X_n(\Q_v)\}$ is $\pi_n^{-1}(J_v^n)$, where $J_v^n$ is the set of algebras $\Q_v[x]/(g_b)$ with $b\in\mathcal M(\Q_v)$ and $D(b)\in n\,\Q_v^{\times2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The orderings with $V(o)=y\sqrt n$ form one orbit of $A_6$, on which $A_6$ acts freely. For $o$ in it, $V(\gamma o)=\gamma(y\sqrt n)=\chi_n(\gamma)\,y\sqrt n$ because $y\in k$; so $\gamma o$, with the positions $1$ and $2$ exchanged when $\epsilon_n(\gamma)=1$, is again in $T_z$. This is an action of $\Gamma_k$, since $\epsilon_n$ is additive and the exchange commutes with the plain action, and $\gamma\ast(o\cdot a)=(\gamma\ast o)\cdot\big((12)^{\epsilon_n(\gamma)}a(12)^{-\epsilon_n(\gamma)}\big)$, which is the torsor condition for $F_n$. Over $X_n$ the same construction is the twist, by $\chi_n$ and $(12)$, of the open and closed subscheme, over $X_n\times\Q(\sqrt n)$, of the scheme of orderings of the roots of $g$ on which $V=y\sqrt n$; it is finite étale over $X_n$.
(b) With $\gamma o=o\cdot\varphi_o(\gamma)$ we get $\gamma\ast o=o\cdot\varphi_o(\gamma)(12)^{\epsilon_n(\gamma)}$, so the cocycle of $T_z$ in the trivialisation $o$ is $\varphi_o\cdot(12)^{\epsilon_n}$, whose image under the bijection of \cref{lem:forms}~(a) is $\varphi_o$. The homomorphism $\varphi_o$ describes the action of $\Gamma_k$ on the roots of $g_b$, that is, on $\Hom_k(k[x]/(g_b),\kbar)$.
(c) The orderings with $V=-y\sqrt n$ are the $o\cdot s$ with $s$ odd, and $\varphi_{o\cdot s}=s^{-1}\varphi_os$.
(d) A point of $X_n(\Q_v)$ is a point $b\in\mathcal M(\Q_v)$ with $nD(b)$ a square, with either square root; apply (b), (c) and \cref{lem:forms}~(b).
\end{proof}

For $n=1$, $F_1=A_6$ and \cref{lem:torsor} is the familiar description of the $A_6$-torsor of orderings with prescribed Vandermonde product.

\begin{lemma}\label{lem:spec}
In the setting of \cref{lem:torsor}, suppose that $X_n$ contains a dense open subscheme isomorphic to an open subscheme of $\mathbb A^r_\Q$. Let $S$ be a finite set of places of $\Q$ and $c_v\in I_v(T_n)$ for $v\in S$. Then there is $z\in X_n(\Q)$ with $[T_z]|_{\Q_v}=c_v$ for every $v\in S$.
\end{lemma}

\begin{proof}
Let $v$ be a place and $z_0=(b_0,y_0)\in X_n(\Q_v)$. For $z=(b,y)\in X_n(\Q_v)$ close to $z_0$, each root of $g_b$ is close to exactly one root of $g_{b_0}$, by continuity of the roots, and the bijection that sends a root of $g_b$ to the nearest root of $g_{b_0}$ commutes with $\Gamma_{\Q_v}$, which acts on $\Qbar_v$ by isometries. It carries an ordering $o$ of the roots of $g_b$ to an ordering $o_0$ of those of $g_{b_0}$ with $\varphi_o=\varphi_{o_0}$ and with $V(o)$ close to $V(o_0)$. If $o_0\in T_{z_0}$, then $V(o)=\pm y\sqrt n$ is close to $y_0\sqrt n\ne0$ while $y\sqrt n$ is close to $y_0\sqrt n$, so $V(o)=y\sqrt n$ and $o\in T_z$. By \cref{lem:torsor}~(b), $[T_z]=[T_{z_0}]$. So $W_v=\{z\in X_n(\Q_v):[T_z]=c_v\}$ is open, and it is non-empty for $v\in S$. Since $X_n$ is smooth, $X_n(\Q_v)$ is a $v$-adic (or real) manifold of dimension $r$ and a non-empty open subset of it is not contained in a proper Zariski-closed subset; so $W_v$ meets $X_n^\circ(\Q_v)$, where $X_n^\circ$ is the given dense open subscheme. As $X_n^\circ$ is isomorphic to an open subscheme of $\mathbb A^r_\Q$, $X_n^\circ(\Q)$ is dense in $\prod_{v\in S}X_n^\circ(\Q_v)$, and a point of $X_n^\circ(\Q)$ in $\prod_{v\in S}(W_v\cap X_n^\circ(\Q_v))$ is the required $z$.
\end{proof}

\begin{lemma}\label{lem:onto}
Let $\varphi\colon\Gamma_\Q\to S_6$ be a homomorphism. If $\varphi(\Gamma_\Q)\cap A_6$ contains an element of order $5$ and an element of order $4$, then $\varphi(\Gamma_\Q)\supseteq A_6$.
\end{lemma}

\begin{proof}
The maximal subgroups of $A_6$ are two classes of subgroups isomorphic to $A_5$, two classes isomorphic to $S_4$, and $3^2{:}4$ \cite[p.~4]{ATLAS}, \cite{ATLASv3}. Groups isomorphic to $A_5$ have no element of order $4$, and $S_4$ and $3^2{:}4$, of orders $24$ and $36$, none of order $5$. So $\varphi(\Gamma_\Q)\cap A_6=A_6$.
\end{proof}

\begin{lemma}\label{lem:aux}
Let $n\in\Q^\times$ and let $S$ be a finite set of places of $\Q$. There are primes $q_1,q_2\notin S$, prime to $2n$ and split in $\Q(\sqrt n)$, and classes $c_{q_1}\in H^1(\Q_{q_1},F_n)$ and $c_{q_2}\in H^1(\Q_{q_2},F_n)$ over the unramified algebras $\Q_{q_1}\oplus\Q_{q_1^5}$ and $\Q_{q_2^2}\oplus\Q_{q_2^4}$. If $c\in H^1(\Q,F_n)$ satisfies $c|_{\Q_{q_i}}=c_{q_i}$ for $i=1,2$, then $\varphi_c(\Gamma_\Q)$ is $A_6$ if $n$ is a square and $S_6$ if not.
\end{lemma}

\begin{proof}
By the Chebotarev density theorem there are primes $q_1,q_2\notin S$, prime to $2n$ and split in $\Q(\sqrt n)$. The unramified algebras $\Q_{q_1}\oplus\Q_{q_1^5}$ and $\Q_{q_2^2}\oplus\Q_{q_2^4}$ have discriminant class $n$, because $n$ is a square at $q_i$ and an unramified algebra $\bigoplus_i\Q_{q^{f_i}}$ has square discriminant if and only if the permutation with cycle type $(f_i)$ is even; so there are classes $c_{q_1}$, $c_{q_2}$ over them (\cref{lem:forms}~(b)). If $c|_{\Q_{q_i}}=c_{q_i}$ for $i=1,2$, then, by \cref{lem:forms}, the restriction of $\varphi_c$ to a decomposition group at $q_i$ corresponds to the algebra prescribed there, so it is unramified with Frobenius of cycle type $51$ for $i=1$ and $42$ for $i=2$. These permutations are even, of orders $5$ and $4$, so they lie in $\varphi_c(\Gamma_\Q)\cap A_6$, and \cref{lem:onto} gives $\varphi_c(\Gamma_\Q)\supseteq A_6$. As $\sgn\circ\varphi_c=\chi_n$, the image is $A_6$ if $n$ is a square and $S_6$ if not.
\end{proof}

\begin{proposition}[{a consequence of \cite[Thm.~1.4]{Scavia}}]\label{prop:scavia}
Let $k$ be a number field, $S$ a finite set of places of $k$ and $c_v\in H^1(k_v,A_6)$ for $v\in S$, with $c_v$ non-trivial at every real place $v\in S$. Then there is $c\in H^1(k,A_6)$, the class of an $A_6$-extension of $k$, with $c|_{k_v}=c_v$ for every $v\in S$. In particular, over a number field with no real place every Grunwald problem for $A_6$ is solved by an $A_6$-extension.
\end{proposition}

\begin{proof}
\Cref{lem:torsor,lem:spec,lem:onto,lem:aux} hold, with the same proofs, for the number field $k$, its places, primes and extensions in place of those of $\Q$, and we use them in that form here and in \cref{rem:Fn}. In this proof and in \cref{rem:Fn} we keep Scavia's letters $p$, $q$, $\lambda$ for the coordinates of $\mathbb A^3_k$, and put $h=\lambda x^6+px^3+x^2+x+q$. Let $\mathcal M\subset\mathbb A^3_k$ be the open subscheme where $\lambda\disc_xh\ne0$, and apply \cref{lem:torsor} to $h$ over $\mathcal M$ with $n=1$. Let $\mathcal Q\subset\mathbb P^5$ be the quadric threefold $\sum x_i=\sum x_i^2=0$, on which $A_6$ permutes the coordinates. By \cite[Prop.~2.1]{Scavia} the function field of $X_1\colon y^2=\disc_xh$ is $k(\mathcal Q)^{A_6}$, which is rational over $k$ by \cite[Thm.~1.4]{Scavia}; so \cref{lem:spec} applies to $T_1$ with $r=3$.

Let $v$ be a place, $L$ a sextic étale algebra over $k_v$, and $\mathcal Q_L\subset\mathbb P(L)$ the quadric $\mathrm{Tr}\,a=\mathrm{Tr}\,a^2=0$. We claim that $L\cong k_v[x]/(h_b)$ for some $b\in\mathcal M(k_v)$ if and only if $\mathcal Q_L(k_v)\ne\emptyset$. If $L\cong k_v[x]/(h_b)$, the class of $x$ is a point of $\mathcal Q_L$, as $h_b/\lambda$ has no terms in $x^5$ and $x^4$. Conversely, the trace form is non-degenerate of rank $5$ on the elements of trace $0$, as $\mathrm{Tr}\,1=6\ne0$, so $\mathcal Q_L$ is a smooth quadric, and if it has a $k_v$-point its $k_v$-points are Zariski dense. Over an algebraic closure of $k_v$ it becomes $\mathcal Q$, which has points with distinct coordinates and $e_4e_5\ne0$, for instance the six roots of $x^6+x^3+x^2+x+1$. So there is $a\in L$ with $\mathrm{Tr}\,a=\mathrm{Tr}\,a^2=0$ whose characteristic polynomial $P=x^6-e_3x^3+e_4x^2-e_5x+e_6$ is separable with $e_4e_5\ne0$. Then $L=k_v[a]\cong k_v[x]/(P)$, and $P(sx)=(s^6/\lambda)\,h_b(x)$ for $s=-e_5/e_4$ and $b=(p,q,\lambda)=(e_3e_5/e_4^2,\,e_4e_6/e_5^2,\,e_5^4/e_4^5)\in\mathcal M(k_v)$ \cite[proof of Prop.~2.1]{Scavia}.

At a finite place $v$, $\mathcal Q_L$ has a $k_v$-point, since every non-degenerate quadratic form of rank at least $5$ over $k_v$ is isotropic \cite[63:19]{OMeara}; at a complex place it has one trivially. At a real place, for $L=\R^{6-2t}\times\C^t$ the trace form has signature $(5-t,t)$ on the elements of trace $0$, so $\mathcal Q_L$ has a real point unless $L=\R^6$. By \cref{lem:torsor}~(d), $I_v(T_1)=H^1(k_v,A_6)$ for every place $v$ that is not real, and at a real place $I_v(T_1)$ consists of the non-trivial class, since $H^1(\R,A_6)$ has two elements, the trivial class, over $\R^6$, and one class over $\R^2\times\C^2$.

Now enlarge $S$ by the two primes of \cref{lem:aux} for $n=1$, prescribing there the classes of that lemma. \Cref{lem:spec} gives $z\in X_1(k)$ with $[T_z]|_{k_v}=c_v$ on the enlarged set, and, by \cref{lem:aux}, $\varphi_{[T_z]}$ is onto $A_6$.
\end{proof}

\begin{remark}\label{rem:Fn}
Scavia's proof gives the same for the forms $F_n$, $n\in k^\times$, except for the class of $\R^6$ at the real places where $n>0$. In this remark only, the notation is that of \cite[(2.2), Prop.~2.8]{Scavia}: let $j=u^3+\frac5{6q}u^2+\frac2{3q}u+\frac p{2q}$, let $\alpha u^2+\beta u+\gamma$ be the remainder of $qu^6+\frac23u^5+\frac13u^4$ modulo $j$ in $\Q(p,q)[u]$, and put $D=\alpha u+\frac5{6q}\alpha-\beta=d_1u+d_0$, $N=D\,(\alpha u^2+\beta u+\gamma)-\alpha^2j=n_1u+n_0$ and $\delta=n_1d_0-n_0d_1$. Then $\delta\ne0$, so $\lambda=N(u)/D(u)$ is a change of coordinate from $\lambda$ to $u$ over $k(p,q)$, and
\[
\disc_xh=q\,j\,D\,\Big(\frac{6^3q^2N\delta}{D^3}\Big)^2
\]
\cite[Lemma~2.10 and the proof of Prop.~2.11]{Scavia}. So the double cover $ny^2=\disc_xh$ is birational to the conic $ny'^2=q\,j\,D$ in the coordinates $(p,y')$ over $k(q,u)$. As $j$ and $D$ are linear in $p$ with different roots, it is geometrically integral, and it has the rational point $(p,y')=(-2qu^3-\frac53u^2-\frac43u,\,0)$, where $j=0$, as in \cite[Cor.~2.12]{Scavia}. Hence $X_n$ is rational over $k$ for every $n\in k^\times$, and the proof of \cref{prop:scavia}, with \cref{lem:aux} for this $n$, gives the conclusion of \cref{thm:wa} for $F_n$ over $k$ for every family $(c_v)$ in which no $c_v$ at a real place is the class of $\R^6$; this excludes nothing when $n$ is negative at every real place of $k$. By \cref{lem:forms}~(c) the same holds for every form of $S_6$ type over $k$. A three-parameter family of sextics whose locus of square discriminant is rational is already in \cite[Prop.~2.1, Thm.~1.4]{Scavia}; the family of \cref{sec:family} is a different one, and it has totally real fibres.
\end{remark}

\section{The family and its rational base}\label{sec:family}

\subsection{The polynomials} Let
\begin{equation}\label{eq:ABED}
\begin{aligned}
A&=d-w-2, & B&=d+2w+1,\\
E&=wd^2-(6w+4)d-4w^2-3w, & \Delta&=d^2+(-w^2+2w+1)d+5w^2+6w+2,
\end{aligned}
\end{equation}
and let $N=N_{d,w}(x)=\sum_{j=0}^6N_jx^j\in\Z[d,w][x]$ be the polynomial with
\begin{equation}\label{eq:N}
\begin{aligned}
N_6={}&-3d^4+(3w^2-12w-3)d^3+(-w^4+6w^3-21w^2-10w)d^2\\&+(9w^4-8w^3+3w^2+12w+4)d-2w^5-18w^4-18w^3-5w^2,\\
N_5={}&0,\\
N_4={}&3d^5+(18w+21)d^4+(-6w^3-12w^2+30w-6)d^3\\&+(6w^4-30w^3+72w^2+42w+12)d^2+(6w^5-51w^4+6w^3-30w^2-60w-24)d\\&+75w^4+90w^3+30w^2,\\
N_3={}&2wd^5+(-30w-32)d^4+(6w^3+4w^2+18w+48)d^3\\&+(-12w^4-6w^3-48w^2-50w-48)d^2+(72w^4+90w^3+84w^2+60w+32)d\\&-60w^4-90w^3-40w^2,\\
N_2={}&(-6w-18)d^5+(-18w+15)d^4+(18w^3+15w^2-54w-63)d^3\\&+(15w^4+108w^3+27w^2+48w+72)d^2\\&+(-36w^5-45w^4-186w^3-117w^2-12)d+30w^5+15w^2,\\
N_1={}&(6w+24)d^5+54wd^4+(-30w^3-12w^2+6w+24)d^3\\&+(-12w^4-114w^3-72w^2-54w-48)d^2\\&+(48w^5+24w^4+126w^3+84w^2-12w)d-48w^5-12w^4+18w^3,\\
N_0={}&(-2w-9)d^5+(-24w-1)d^4+(12w^3+2w^2+12w)d^3\\&+(4w^4+36w^3+42w^2+24w+12)d^2\\&+(-18w^5-9w^4-28w^3-24w^2)d+20w^5+15w^4.
\end{aligned}
\end{equation}
Let $Q=\Delta x^2-Ex+(-d^3-(2w+1)d^2+(w^2-2w-2)d+4w^3+3w^2)$, and let $R=R_2x^2+R_1x+R_0$ with
\begin{align*}
R_2={}&d^5+(-w^2+2w-5)d^4+(11w^2-12w-1)d^3+(6w^3-45w^2-30w-7)d^2\\&+(-36w^3-11w^2+16w+8)d+30w^3+46w^2+24w+4,\\
R_1={}&2wd^5+(-24w-8)d^4+(-20w^2+72w+48)d^3+(132w^2+52w-24)d^2\\&+(48w^3-60w^2-90w-16)d-48w^3-52w^2-12w,\\
R_0={}&-d^6+(-2w+5)d^5+(4w^2+28w+1)d^4+(-2w^3-9w^2-90w-41)d^3\\&+(-51w^2+32w+40)d^2+(-18w^3+41w^2+32w-4)d+20w^3+15w^2 .
\end{align*}

\begin{proposition}\label{prop:N}
Identically in $\Z[d,w][x]$:
\begin{enumerate}
\item $N=(x-1)^3C$ for a cubic $C\in\Z[d,w][x]$;
\item the coefficient $N_5$ of $x^5$ vanishes;
\item $E^2N+A^4B^5(x^2-d)^3=Q^2R$.
\end{enumerate}
\end{proposition}

These are polynomial identities. They say that the rational function $N/(x^2-d)^3$ of degree $6$ has a triple zero at $x=1$, triple poles at $\pm\sqrt d$, two double points over the value $-A^4B^5/E^2$, and a simple critical point at $x=\infty$, with value $N_6$; by the Riemann--Hurwitz formula ($2\cdot6-2=4+2+2+1+1$) there is exactly one more simple critical point. So $(d,w)$ parametrises a family of covers of the line with, for general $(d,w)$, five branch points, of types $(3,3)$, $(3)$, $(2,2)$, $(2)$ and $(2)$, in which one of the two simple branch points has rational branch value. The polynomial $N$ arises as follows: for a monic quadratic $x^2+ux+v$ the conditions (a) and $N+s_1(x^2-d)^3=(x^2+ux+v)^2\cdot(\text{quadratic})$ are linear in the coefficients of $N$, the quadratic and $s_1$, with a one-dimensional space of solutions for general $(d,u,v)$; condition (b) holds on a surface in the $(d,u,v)$-space that is parametrised by $u=-E/\Delta$, $v=-d+uw$; and $N$ is the solution with $s_1=1$ on that surface, multiplied by $A^4B^5/E^2$ to clear denominators. In the coordinate $s$ of \eqref{eq:family} the five branch values are $\infty$, $0$, $-A^4B^5/E^2$, $N_6$ and one more.

\enlargethispage{3\baselineskip}
\subsection{The discriminant}
For $b=(d,w,s)$ let $g_b=N_{d,w}-s(x^2-d)^3$ as in \eqref{eq:family}. Its leading coefficient is $N_6-s$.

\begin{proposition}\label{prop:disc}
Let
\[
\begin{aligned}
\mathcal G_1&=(w+6)d^2+(-3w^2+3w-4)d+5w^2,\\
\mathcal G_3&=4d^3-(w^2+32)d^2+(14w^2-24w+16)d-25w^2,\\
\mathcal G_4&=d^4-7d^3-6wd^2+(-2w^3+3w^2-12w-12)d+20w^3+15w^2,
\end{aligned}
\]
and $r_1=6^6d^3(d-1)^8(d-w^2)^4\mathcal G_3^2$, $r_0=-6^6(d-1)^8(d-w^2)^3\mathcal G_1^4\mathcal G_4$. Then $r_1N_6+r_0\ne0$, and, identically in $\Z[d,w][s]$,
\begin{equation}\label{eq:disc}
\disc_x g_b=s^2\,(E^2s+A^4B^5)^2\,(s-N_6)\,(r_1s+r_0).
\end{equation}
\end{proposition}

The shape of \eqref{eq:disc} can be seen without computing the discriminant. The discriminant is divisible by $s^2$ because $g_b$ has the triple root $1$ at $s=0$ (\cref{prop:N}~(a)), by $(E^2s+A^4B^5)^2$ because of the two double roots of $E^2g_b$ at $s=-A^4B^5/E^2$ (\cref{prop:N}~(c)), and by $s-N_6$ because the coefficients of $x^6$ and $x^5$ both vanish there; and its degree in $s$ is at most $10-4$, since $(x^2-d)^3$ has two triple roots. What the computation adds is the remaining linear factor $r_1s+r_0$, and that it is not proportional to $s-N_6$. Its root $-r_0/r_1$ is the branch value of the second simple critical point, the zero of $(x^2-d)N'-6xN$ other than $1$ and the zeros of $Q$: $N(x_0)/(x_0^2-d)^3=-r_0/r_1$ identically, where
\[
x_0=-d\big((w+4)d-2w^2+w\big)/\big(2d^2-(w^2-2w+4)d+5w^2\big).
\]

\subsection{The admissible locus, the double covers and their torsors}
A point $b=(d,w,s)$ over a field $k\supseteq\Q$ is \emph{admissible} if $A\,B\,E\,\Delta\ne0$ at $(d,w)$ and $g_b$ is separable of degree $6$; by \eqref{eq:disc} this means $ABE\Delta\cdot s\,(E^2s+A^4B^5)(s-N_6)(r_1s+r_0)\ne0$. Its \emph{fibre algebra} is $L_b=k[x]/(g_b)$. The condition $ABE\Delta\ne0$ keeps the value $-A^4B^5/E^2$, over which \cref{prop:N}~(c) puts two double points, away from $0$ and $\infty$, and $Q$ of degree $2$ in $x$, as $\lead_xQ=\Delta$. Let $\mathcal U\subset\mathbb A^3_\Q$ be the open subscheme of admissible points. On $\mathcal U$ the leading coefficient and the discriminant of $g$ are invertible, so for every $n\in\Q^\times$ \cref{lem:torsor} applies with $\mathcal M=\mathcal U$; we write $X_n$ for the double cover $ny^2=\disc_xg_b$ of $\mathcal U$ and $T_n\to X_n$ for the $F_n$-torsor of \cref{lem:torsor}.

\begin{lemma}\label{lem:base}
For every $n\in\Q^\times$ the variety $X_n$ is geometrically integral, and the maps
\[
(d,w,s,y)\longmapsto\Big(d,w,\ \mu=\frac{y}{s\,(E^2s+A^4B^5)(s-N_6)}\Big),\]\[
(d,w,\mu)\longmapsto\Big(d,w,\ s=\frac{n\mu^2N_6+r_0}{n\mu^2-r_1},\ y=\mu\,s\,(E^2s+A^4B^5)(s-N_6)\Big)
\]
are inverse isomorphisms between a dense open subscheme of $X_n$ and an open subscheme of $\mathbb A^3_\Q$.
\end{lemma}

\begin{proof}
Put $y=y'\,s\,(E^2s+A^4B^5)$; by \eqref{eq:disc} the equation of $X_n$ becomes $ny'^2=(s-N_6)(r_1s+r_0)$, a conic over $\Q(d,w)$ with the rational point $(s,y')=(N_6,0)$, smooth because $r_1\ne0$ and $r_1N_6+r_0\ne0$. Since $(s-N_6)(r_1s+r_0)$ has two distinct roots, it is not a square in $\Qbar(d,w)[s]$, and the conic is geometrically integral. The lines $y'=\mu(s-N_6)$ through the rational point meet the conic again where $n\mu^2(s-N_6)=r_1s+r_0$, which gives the formulas.
\end{proof}

By \cref{lem:torsor}~(d) and \cref{lem:forms}~(b) we obtain the link between fibre algebras and local images.

\begin{corollary}\label{cor:image}
Let $n\in\Q^\times$ and $v$ a place of $\Q$. Then $I_v(T_n)=\pi_n^{-1}(J_v^n)$, where $J_v^n$ is the set of fibre algebras $L_b$, $b\in\mathcal U(\Q_v)$, with $\disc L_b\in n\,\Q_v^{\times2}$. In particular, if every sextic étale algebra over $\Q_v$ of discriminant class $n$ is a fibre algebra at an admissible point of $\Q_v^3$, then $I_v(T_n)=H^1(\Q_v,F_n)$.
\end{corollary}

\section{Proof of \texorpdfstring{\cref{thm:wa}}{Theorem 1.1}}\label{sec:proofwa}

Fix $n\in\Q^\times$, and let $X_n$ and $T_n$ be as in \cref{sec:family}. By \cref{lem:base}, \cref{lem:spec} applies to $T_n$ with $r=3$.

\begin{lemma}\label{lem:onetwin}
Let $v_0$ be a place of $\Q$. Suppose that for every place $v\ne v_0$ every sextic étale algebra over $\Q_v$ with discriminant in $n\Q_v^{\times2}$ is a fibre algebra at a point of $\mathcal U(\Q_v)$, and that every sextic étale algebra over $\Q_{v_0}$ with discriminant in $n\Q_{v_0}^{\times2}$ is a fibre algebra at a point of $\mathcal U(\Q_{v_0})$ or the twin of one. Then for every finite set $S$ of places and all $c_v\in H^1(\Q_v,F_n)$, $v\in S$, there is $c\in H^1(\Q,F_n)$ with $c|_{\Q_v}=c_v$ for all $v\in S$, and $c$ can be chosen with $\varphi_c(\Gamma_\Q)=A_6$ if $n$ is a square and $\varphi_c(\Gamma_\Q)=S_6$ if not.
\end{lemma}

\begin{proof}
We follow the argument of \cite[Lemma~4.2]{KN}. By \cref{cor:image}, $I_v(T_n)=H^1(\Q_v,F_n)$ for $v\ne v_0$, and, since $\theta_*(\pi_n^{-1}(J))=\pi_n^{-1}(J^\theta)$ (\cref{sec:forms}),
\[
I_{v_0}(T_n)\cup\theta_*\big(I_{v_0}(T_n)\big)=H^1(\Q_{v_0},F_n).
\]
We may assume $v_0\in S$. Let $q_1,q_2$ and $c_{q_1},c_{q_2}$ be as in \cref{lem:aux}, and put $S'=S\cup\{q_1,q_2\}$.
If $c_{v_0}\in I_{v_0}(T_n)$, then $c_v\in I_v(T_n)$ for every $v\in S'$, and \cref{lem:spec} gives $z\in X_n(\Q)$ with $[T_z]|_{\Q_v}=c_v$ for $v\in S'$; put $c=[T_z]$. Otherwise $c_{v_0}=\theta_*(c'_{v_0})$ with $c'_{v_0}\in I_{v_0}(T_n)$; put $c'_v=\theta_*^{-1}(c_v)$ for the other $v\in S'$, which lies in $I_v(T_n)=H^1(\Q_v,F_n)$, take $z\in X_n(\Q)$ with $[T_z]|_{\Q_v}=c'_v$ for $v\in S'$ by \cref{lem:spec}, and put $c=\theta_*[T_z]$, the class of $\theta\circ\varphi_{[T_z]}$. As $\theta_*$ commutes with restriction, in both cases $c|_{\Q_v}=c_v$ for every $v\in S'$.
By \cref{lem:aux}, $\varphi_c(\Gamma_\Q)$ is $A_6$ if $n$ is a square and $S_6$ if not.
\end{proof}

The decision to compose with $\theta$ is made once, for the global class, and it then acts at every place of $S$ at once. That is why one exceptional place is all the argument allows: at the places where the local image is everything, both choices are available, so only $v_0$ decides. With two places $v_0,v_1$ at which the local image is not everything, a family $(c_v)$ with $c_{v_0}\notin I_{v_0}(T_n)$ and $c_{v_1}\notin\theta_*(I_{v_1}(T_n))$ would be reached by neither choice.

\begin{proof}[Proof of \cref{thm:wa}]
Let $F$ be a form of $A_6$ over $\Q$ of $S_6$ type, and let $n\in\Q^\times$ be such that its outer action is $\chi_n$; for $F=A_6$ take $n=1$. By \cref{lem:forms}~(c), $H^1(\Q,F)$ and $H^1(\Q_v,F)$ are identified with $H^1(\Q,F_n)$ and $H^1(\Q_v,F_n)$, compatibly with restriction, so it is enough to treat $F_n$. By \cref{thm:local}~(a), at every place $v\ne3$ every sextic étale algebra over $\Q_v$, in particular every one with discriminant in $n\Q_v^{\times2}$, is a fibre algebra at an admissible point; and by \cref{thm:local}~(b) every sextic étale algebra over $\Q_3$ is a fibre algebra at an admissible point or the twin of one. So \cref{lem:onetwin} with $v_0=3$ applies, and gives $c\in H^1(\Q,F_n)$ with $c|_{\Q_v}=c_v$ for $v\in S$ and with $\varphi_c$ onto $A_6$ if $n$ is a square and onto $S_6$ if not. For $n=1$ the class $c$ is that of the $A_6$-extension of $\Q$ cut out by $\varphi_c$, which is (a). For $n$ not a square, $\varphi_c$ defines an $S_6$-extension of $\Q$ in which the fixed field of $A_6$ is the field of $\sgn\circ\varphi_c=\chi_n$, namely $\Q(\sqrt n)$, which is (b). When $n\notin-1\cdot\Q_3^{\times2}$, \cref{prop:three} shows that every sextic algebra over $\Q_3$ of discriminant class $n$ is a fibre algebra, so in that case the local image of $T_n$ is everything at every place and the proof of \cref{lem:onetwin} does not use $\theta$.
\end{proof}

\begin{proof}[Proof of \cref{cor:hs}]
As $\kappa_Y$ takes values in $S_6/A_6$, it is $\chi_n$ for some $n\in\Q^\times$, and $\gamma\mapsto(12)^{\epsilon_n(\gamma)}$ is a homomorphism $\Gamma_\Q\to S_6\subset\Aut(A_6)$ that lifts it; so $Y(\Q)\ne\emptyset$ by \cref{lem:springer}. For $y\in Y(\Q)$ with stabiliser $F\subset\SL_{m,\Q}$ we have $Y\cong\SL_m/F$, and $F$ is a form of $A_6$ whose outer action is $\kappa_Y$ (take $x=y$ and $a_\gamma=1$ in \cref{sec:hasse}), so $F$ is of $S_6$ type. By \cite[Prop.~2.4]{DLAN17}, weak approximation on $\SL_m/F$ is equivalent to the surjectivity of \eqref{eq:W} for $k=\Q$, this $F$ and every finite $S$, which is \cref{thm:wa}.
\end{proof}

\section{Tame clusters and the tame sextic algebras}\label{sec:clusters}

Throughout this section and the next, $p$ is a prime, $v$ is the valuation of $\Qbar_p$ with $v(p)=1$, $\Q_{p^f}$ is the unramified extension of $\Q_p$ of degree $f$ and $\Z_{p^f}$ its ring of integers, with residue field $\F_q$, $q=p^f$. For $c\in\Q_{p^f}^\times$ with $v(c)$ prime to $e$ and $p\nmid e$ we write $\Q_{p^f}(\sqrt[e]{c})$ for the field $\Q_{p^f}[T]/(T^e-c)$, which is totally ramified of degree $e$ over $\Q_{p^f}$. A bar denotes reduction modulo $p$, and $\leg{\cdot}$ is the Legendre symbol.

\subsection{Clusters of roots} The fibre algebras of the family will be computed from the reduction of $g_b$ modulo $p$ and from a Newton polygon at each multiple root of the reduction.

\begin{lemma}\label{lem:hensel}
Let $\Phi\in\Zp[x]$ be of degree $n$ with coprime coefficients, and suppose its reduction $\bar\Phi$ has degree $n-k$. Counting roots with multiplicity, $\Phi$ has exactly $k$ roots of negative valuation; their inverses are the roots of positive valuation of $y^n\Phi(1/y)$; and $\Qp[x]/(\Phi)\cong L_{\mathrm{fin}}\oplus L_\infty$, where $L_\infty$ is the algebra of the roots of positive valuation of $y^n\Phi(1/y)$ and $L_{\mathrm{fin}}=\bigoplus_hL_h$ over the irreducible factors $h$ of $\bar\Phi$. Here, if $h$ has degree $f$ and multiplicity $e$ and $\alpha\in\Z_{p^f}$ lifts a root of $h$, then $L_h\cong\Q_{p^f}[y]/(G)$, where $G$ is the monic polynomial whose roots are the $e$ roots of positive valuation of $\Phi(\alpha+y)$.
\end{lemma}

\begin{proof}
The Newton polygon of $\Phi$ shows that exactly $k$ roots have negative valuation; they form a Galois-stable set, so $\Phi=\Phi_1\Phi_2$ over $\Qp$ with $\Phi_2$ carrying them, and $\Phi_1$, suitably scaled, is monic and integral with reduction $\bar\Phi/\lead(\bar\Phi)$. By Hensel's lemma $\Phi_1=\prod_h\Phi_h$ with $\Phi_h$ monic and $\bar\Phi_h=h^e$. Over $\Z_{p^f}$ the polynomial $h$ splits into distinct linear factors permuted simply transitively by $\Gal(\Q_{p^f}/\Qp)$, so $\Phi_h$ is a product of $f$ conjugate factors, one of which reduces to $(x-\bar\alpha)^e$; by Galois descent $\Qp[x]/(\Phi_h)$ is isomorphic to the algebra of that factor over $\Q_{p^f}$, whose roots are $\alpha+y$ with $y$ as in the statement (the roots of $\Phi_2(\alpha+y)$ have negative valuation). Finally $x\mapsto1/x$ identifies $\Qp[x]/(\Phi_2)$ with $L_\infty$.
\end{proof}

\begin{lemma}[{cf.~\cite[Thm.~1.19]{GMN12}}]\label{lem:newton}
Let $K=\Q_{p^f}$ and $\Phi=\sum_kc_ky^k\in\Z_{p^f}[y]$ with $c_0\ne0$. Let $\mathcal S$ be a side of negative slope of the Newton polygon of $\Phi$, from $(k_1,v_1)$ to $(k_2,v_2)$, write $(k_2-k_1,v_1-v_2)=g_{\mathcal S}\cdot(\nu,m)$ with $\gcd(\nu,m)=1$, and put
\[
r_{\mathcal S}(X)=\sum_{j=0}^{g_{\mathcal S}}\big(c_{k_1+j\nu}\,p^{-(v_1-jm)}\bmod p\big)X^j\in\F_q[X].
\]
Assume $p\nmid\nu$ and $r_{\mathcal S}$ separable. Then $\Phi$ has $k_2-k_1$ roots of valuation $m/\nu$, these roots are simple, and their algebra over $K$ is $\bigoplus_\rho\Q_{p^{f\deg\rho}}\big(\sqrt[\nu]{p\,\tilde X_\rho^{\,m^*}}\big)$, where $\rho$ runs over the irreducible factors of $r_{\mathcal S}$, $\tilde X_\rho$ is a unit of $\Z_{p^{f\deg\rho}}$ lifting a root of $\rho$, and $mm^*\equiv1\bmod\nu$ (for $\nu=1$ the summand is $\Q_{p^{f\deg\rho}}$). If this holds for every side of negative slope, the algebra of all roots of positive valuation of $\Phi$ is the sum over these sides.
\end{lemma}

\begin{proof}
Let $\varpi^\nu=p$ and $M=K(\varpi)$. Every point $(k,v(c_k))$ lies on or above the line through $\mathcal S$, so $v(c_k)+km/\nu\ge h_0:=v_1+k_1m/\nu$, with equality exactly at the points of the polygon on $\mathcal S$, which have $k\equiv k_1\bmod\nu$. Hence $\Psi(\xi)=\Phi(\varpi^m\xi)/\varpi^{\nu h_0}$ has coefficients in the integers of $M$ and reduces to $\xi^{k_1}r_{\mathcal S}(\xi^\nu)$. As $p\nmid\nu$ and $r_{\mathcal S}$ is separable with $r_{\mathcal S}(0)\ne0$, the polynomial $r_{\mathcal S}(\xi^\nu)$ is separable with non-zero roots, so by Hensel's lemma the unit roots of $\Psi$ are simple and reduce bijectively onto its roots. The roots $y$ of $\Phi$ with $v(y)=m/\nu$ are the $\varpi^m\xi$ with $\xi$ a unit root of $\Psi$: there are $k_2-k_1$ of them. For such $y$ the unit $y^\nu/p^m=\xi^\nu$ reduces to a root of a factor $\rho$ of $r_{\mathcal S}$, so the residue field of $K(y)$ contains $\F_q(\bar\xi^\nu)$, of degree $\deg\rho$ over $\F_q$, and $e(K(y)/K)\ge\nu$; hence $[K(y):K]\ge\nu\deg\rho$. The roots over $\rho$ are $\nu\deg\rho$ in number and Galois-stable, so they are the conjugates of $y$, and $K(y)$ has ramification index $\nu$ and contains $K'=\Q_{p^{f\deg\rho}}$. Writing $y^\nu/p^m=\tilde X_\rho(1+\mathfrak m)$ with $\mathfrak m$ in the maximal ideal, $1+\mathfrak m$ is a $\nu$-th power, so $K(y)$ contains $T$ with $T^\nu=p^m\tilde X_\rho$, and $T'=T^{m^*}/p^{(mm^*-1)/\nu}$ satisfies the Eisenstein equation $T'^\nu=p\tilde X_\rho^{\,m^*}$ over $K'$. Hence $K(y)=K'(T')$. Sides of different slopes carry disjoint Galois-stable sets of roots.
\end{proof}

Two cases are used repeatedly.

\begin{corollary}\label{cor:kummer}
In \cref{lem:hensel}, let $h$ have multiplicity $e\ge2$ with $p\nmid e$, and write $\Phi(\alpha+y)=\sum_kc_ky^k$ over $\Z_{p^f}$, so that $c_e$ is a unit.
\begin{enumerate}
\item \textup{(Kummer type.)} If $m=v(c_0)\ge1$ is prime to $e$ and $e\,v(c_k)>m(e-k)$ for $0<k<e$, then $L_h\cong\Q_{p^f}\big(\sqrt[e]{-c_0/c_e}\big)$. For $m=1$ the inequalities hold automatically, and $-c_0/c_e$ may be changed by a factor in $1+p\Z_{p^f}$, which is an $e$-th power; in particular only $c_0\bmod p^2$ and $c_e\bmod p$ matter, and $c_0\bmod p^2$ does not depend on the lift $\alpha$.
\item \textup{(Unramified type.)} If there is an integer $\mu\ge1$ with $v(c_k)\ge\mu(e-k)$ for $0\le k\le e$ and the polynomial $\sum_{k\le e}(c_kp^{-\mu(e-k)}\bmod p)\,Y^k\in\F_q[Y]$ is separable of degree $e$ with non-zero constant term, with irreducible factors $\rho_j$, then $L_h\cong\bigoplus_j\Q_{p^{f\deg\rho_j}}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The negative-slope part of the Newton polygon of $\Phi(\alpha+y)$ is the single segment from $(0,m)$ to $(e,0)$, with no other lattice point on it as $\gcd(m,e)=1$; apply \cref{lem:newton} with $g_{\mathcal S}=1$, $\nu=e$; then $\Q_{p^f}(\sqrt[e]{p\,\tilde X^{m^*}})=\Q_{p^f}(\sqrt[e]{p^m\tilde X})$ by the last step of the proof of \cref{lem:newton}, with $p^m\tilde X\equiv-c_0/c_e$ up to a factor in $1+p\Z_{p^f}$. When $m=1$, $v(c_k)\ge1$ for $k<e$ because $\bar\alpha$ is a root of multiplicity $e$ of $\bar\Phi$; and $\Phi(\alpha+p\beta)\equiv\Phi(\alpha)\bmod p^2$ since $\Phi'(\alpha)\equiv0\bmod p$.
(b) is \cref{lem:newton} with $\nu=1$: the side from $(0,e\mu)$ to $(e,0)$, of slope $-\mu$.
\end{proof}

In each chart below, every root of $g_b$ is accounted for: as a simple root lifting a simple root of the reduction (\cref{lem:hensel}); as one of the roots counted by \cref{lem:newton} or \cref{cor:kummer} on a side with separable residual polynomial; or, in \cref{lem:chartF3}, as the rational root $x=-2$, which is simple because the quotient $g_b/(x+2)$ does not vanish there. All of these roots are simple and pairwise distinct. So $g_b$ is separable, and since its leading coefficient $N_6-s$ and $ABE\Delta$ are non-zero in each chart, $b$ is admissible.

\begin{lemma}\label{lem:labels}
Let $p\nmid e$ and $K=\Q_{p^f}$.
\begin{enumerate}
\item Every totally ramified extension of $K$ of degree $e$ is $K(\sqrt[e]{p\eta})$ for a unit $\eta$ of $\Z_{p^f}$.
\item $K(\sqrt[e]{p\eta})$ and $K(\sqrt[e]{p\eta'})$ are isomorphic over $\Qp$ if and only if $\bar\eta'\in\mathrm{Frob}^i(\bar\eta)\cdot(\F_q^\times)^e$ for some $i$.
\item In $\Qp^\times/\Qp^{\times2}$, $\disc\big(K(\sqrt[e]{p\eta})/\Qp\big)=\disc(K/\Qp)^e\cdot N_{K/\Qp}\big((-1)^{e(e-1)/2}e^e(-p\eta)^{e-1}\big)$, and $\disc(K/\Qp)$ is a unit, which is a square if and only if $f$ is odd.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the classification of tamely and totally ramified extensions \cite[Ch.~II, (3.5)]{FV02}, the uniformisers of $K$ being the $p\eta$. (b) An isomorphism over $\Qp$ restricts to a power of the Frobenius on $K$, so we may assume $i=0$ and an isomorphism over $K$; if the fields are equal, they contain an $e$-th root of $\eta'/\eta$, which generates an unramified subextension of a totally ramified extension and so lies in $K$; the converse is clear. (c) is the tower formula for discriminants with $\disc(T^e-p\eta)=(-1)^{e(e-1)/2}e^e(-p\eta)^{e-1}$.
\end{proof}

\subsection{The tame sextic algebras}\label{subsec:types}
Let $p\ge7$. Every sextic étale algebra over $\Qp$ is tame, so by \cref{lem:labels} it is a product $\prod_i\Q_{p^{f_i}}(\sqrt[e_i]{p\eta_i})$, with the convention that the factor is $\Q_{p^{f_i}}$ when $e_i=1$, and $\sum_ie_if_i=6$. In terms of the homomorphism $\Gamma_{\Qp}\to S_6$, a generator $\sigma$ of tame inertia acts with cycles of length $e_i$, each repeated $f_i$ times, and a Frobenius $\tau$ satisfies $\tau\sigma\tau^{-1}=\sigma^p$. The discriminant has even valuation exactly when $\sigma$ is even, and is a square exactly when $\sigma$ and $\tau$ are both even. We name algebras by the conjugacy class of $\sigma$ in $S_6$; for $\sigma\in A_6$ these are $1$, $2A$ (type $2^21^2$), $3A$ (type $31^3$), $3B$ (type $3^2$), $4A$ (type $42$) and $5$ (type $51$). We write $\eta$, $\eta'$, $\eta_i$ for units of $\Zp$, $\gamma$ for a unit of $\Z_{p^2}$ or $\Z_{p^3}$, and $\eta_-$, $\gamma_-$ for units whose reductions are non-squares.

\begin{proposition}\label{prop:types}
Let $p\ge7$. The sextic étale algebras over $\Qp$ are those of \cref{tab:types}: \textup{(a)} those with square discriminant, \textup{(b)} those whose discriminant is a non-square unit times a square, and \textup{(c)} those whose discriminant has odd valuation, each by the class of $\sigma$. In each case the algebras listed are pairwise non-isomorphic once the units are taken modulo the equivalence of \cref{lem:labels}~(b).
\end{proposition}

\begin{table}[ht]
\caption{The sextic étale algebras over $\Qp$, $p\ge7$, by the discriminant class and the class of the inertia generator $\sigma$ (\cref{prop:types}).}\label{tab:types}
\centering\small
\begin{tabular}{l>{\raggedright\arraybackslash}p{2.55in}>{\raggedright\arraybackslash}p{2.55in}}
\toprule
$\sigma$ & (a) square discriminant & (b) a non-square unit times a square\\
\midrule
$1$ & unramified, of cycle type $1^6$, $2^21^2$, $31^3$, $3^2$, $42$, $51$ & unramified, of cycle type $21^4$, $2^3$, $41^2$, $6$, $321$\\
$2A$ & $\Qp^2\oplus\Qp(\sqrt{p\eta})^2$ (two, according to the class of $\eta$), $\Q_{p^2}\oplus\Qp(\sqrt p)\oplus\Qp(\sqrt{p\eta_-})$, $\Qp^2\oplus\Q_{p^2}(\sqrt p)$, $\Q_{p^2}\oplus\Q_{p^2}(\sqrt{p\gamma_-})$ & $\Qp^2\oplus\Qp(\sqrt p)\oplus\Qp(\sqrt{p\eta_-})$, $\Q_{p^2}\oplus\Qp(\sqrt{p\eta})^2$ (two), $\Qp^2\oplus\Q_{p^2}(\sqrt{p\gamma_-})$, $\Q_{p^2}\oplus\Q_{p^2}(\sqrt p)$\\
$3A$ & $p\equiv1\bmod3$: $\Qp(\sqrt[3]{p\eta})\oplus\Qp^3$, $\Qp(\sqrt[3]{p\eta})\oplus\Q_{p^3}$; $p\equiv2\bmod3$: $\Qp(\sqrt[3]p)\oplus\Qp\oplus\Q_{p^2}$ & $p\equiv1\bmod3$: $\Qp(\sqrt[3]{p\eta})\oplus\Qp\oplus\Q_{p^2}$; $p\equiv2\bmod3$: $\Qp(\sqrt[3]p)\oplus\Qp^3$, $\Qp(\sqrt[3]p)\oplus\Q_{p^3}$\\
$3B$ & $\Qp(\sqrt[3]{p\eta_1})\oplus\Qp(\sqrt[3]{p\eta_2})$ & $\Q_{p^2}(\sqrt[3]{p\gamma})$\\
$4A$ & $\Qp(\sqrt[4]{p\eta})\oplus\Qp(\sqrt{-p\eta})$ & $\Qp(\sqrt[4]{p\eta})\oplus\Qp(\sqrt{p\eta'})$ with $-\eta\eta'$ a non-square\\
$5$ & $\Qp(\sqrt[5]{p\eta})\oplus\Qp$ if $p\equiv\pm1\bmod5$, none otherwise & $\Qp(\sqrt[5]p)\oplus\Qp$ if $p\equiv\pm2\bmod5$, none otherwise\\
\midrule
$\sigma$ & \multicolumn{2}{l}{(c) discriminant of odd valuation}\\
\midrule
$21^4$ & \multicolumn{2}{>{\raggedright\arraybackslash}p{5.2in}}{$\Qp(\sqrt{p\eta})\oplus U$ with $U$ an unramified quartic algebra}\\
$2^3$ & \multicolumn{2}{>{\raggedright\arraybackslash}p{5.2in}}{$\Qp(\sqrt{p\eta_1})\oplus\Qp(\sqrt{p\eta_2})\oplus\Qp(\sqrt{p\eta_3})$, $\Qp(\sqrt{p\eta})\oplus\Q_{p^2}(\sqrt{p\gamma})$, $\Q_{p^3}(\sqrt{p\gamma})$}\\
$41^2$ & \multicolumn{2}{>{\raggedright\arraybackslash}p{5.2in}}{$\Qp(\sqrt[4]{p\eta})\oplus\Qp^2$, $\Qp(\sqrt[4]{p\eta})\oplus\Q_{p^2}$}\\
$6$ & \multicolumn{2}{>{\raggedright\arraybackslash}p{5.2in}}{$\Qp(\sqrt[6]{p\eta})$}\\
$321$ & \multicolumn{2}{>{\raggedright\arraybackslash}p{5.2in}}{$\Qp(\sqrt[3]{p\eta})\oplus\Qp(\sqrt{p\eta'})\oplus\Qp$}\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Sort the products of \cref{lem:labels} by the cycle type of $\sigma$ and compute the discriminant class by \cref{lem:labels}~(c). For instance, for $4A$ the discriminant of $\Qp(\sqrt[4]{p\eta})\oplus\Qp(\sqrt{p\eta'})$ is $-256(p\eta)^3\cdot4p\eta'$, which has the class of $-\eta\eta'$; for $5$ it is $5^5(p\eta)^4$, of the class of $5$, a square exactly when $p\equiv\pm1\bmod5$; for $2A$ the two ramified quadratic extensions of $\Q_{p^2}$ have discriminants whose norms have the classes of $1$ and of a non-square unit. The other cases are similar.
\end{proof}

\section{Large primes: charts and point counts}\label{sec:large}

In this section $p\ge7$ is a prime, $P=x^2-d$, and $b=(d,w,s)\in\Qp^3$. We prove \cref{thm:local}~(a) for every sextic étale algebra $L$ over $\Qp$ at every $p$ from a threshold that depends on the discriminant class of $L$ and on the class of its inertia generator $\sigma$ (\cref{subsec:types}); \cref{tab:plan} lists the charts and the thresholds, and for $p\ge10831$ every $L$ is reached (\cref{cor:large}).

\begin{table}[ht]
\caption{The charts of \cref{sec:large}, by the discriminant class of $L$ and the class of the inertia generator $\sigma$: the chart lemma, the point count it needs, and the primes it covers.}\label{tab:plan}
\centering
\begin{tabular}{llll}
\toprule
$\sigma$ & chart & point count & primes\\
\midrule
\multicolumn{4}{l}{square discriminant (\cref{thm:sq})}\\
$1$ & \cref{lem:chartU} & \cref{prop:U} & $p\ge10831$\\
$2A$ & \cref{lem:chartC} & \cref{prop:C} & $p\ge2297$\\
$3A$ & \cref{lem:chartA1} &  & $p\ge7$\\
$3B$ & \cref{lem:chartB1} &  & $p\ge7$\\
$4A$ & \cref{lem:chartD} &  & $p\ge7$\\
$5$ & \cref{lem:chartE} &  & $p\ge7$\\
\midrule
\multicolumn{4}{l}{discriminant a non-square unit times a square (\cref{thm:nsq})}\\
$1$ & \cref{lem:chartU} & \cref{prop:U} & $p\ge10831$\\
$2A$ & \cref{lem:chartC} & \cref{prop:C} & $p\ge2297$\\
$3A$ & \cref{lem:plainA} & \cref{prop:cubic} & $p\ge1373$\\
$3B$ & \cref{lem:plainB} & \cref{prop:cube} & $p\ge227$\\
$4A$ & \cref{lem:chartD} &  & $p\ge7$\\
$5$ & \cref{lem:chartE} &  & $p\ge7$\\
\midrule
\multicolumn{4}{l}{discriminant of odd valuation (\cref{thm:odd})}\\
$6$ & \cref{lem:chartZ} &  & $p\ge11$\\
$321$ & \cref{lem:chartF3} &  & $p\ge11$\\
$2^3$ & \cref{lem:chartY} &  & $p\ge11$\\
$41^2$ & \cref{lem:chartF1} &  & $p\ge17$\\
$21^4$ & \cref{lem:chartT} & \cref{prop:quartic} & $p\ge173$\\
\bottomrule
\end{tabular}
\end{table}

Each algebra is found in an explicit chart, a neighbourhood of a place of the parameter space where two branch values of $N/P^3$ meet or a branch value meets $s$, and the fibre algebra on the chart is computed by \cref{lem:hensel,lem:newton}. In the coordinate $s$ the branch values are $\infty$, $0$, $-A^4B^5/E^2$, $N_6$ and $-r_0/r_1$, of types $(3,3)$, $(3)$, $(2,2)$, $(2)$ and $(2)$ (\cref{prop:N,prop:disc}). With $s$ near one of them, the inertia is of class $3B$ near $\infty$ (\cref{lem:plainB}), $3A$ near $0$ (\cref{lem:plainA}), $2A$ near $-A^4B^5/E^2$ (\cref{lem:chartC}), and a transposition near $N_6$ (\cref{lem:chartT}, with $d$ near $w+2$). On $A=0$ and on $B=0$ the value $-A^4B^5/E^2$ meets $0$, and $N$ becomes $c_D(x-1)^4(x+2)^2$, respectively $c_E(x-1)^5(x+5)$, by \ref{I:D} and \ref{I:E}; with $s$ near $0$ this gives $4A$ and $5$ (\cref{lem:chartD,lem:chartE}). At $d=0$ the two triple poles $\pm\sqrt d$ meet, and $s$ near $\infty$ gives a $6$-cycle (\cref{lem:chartZ}); at $(d,w)=(0,-\frac12)$, where also $B=0$, $N/P^3$ becomes $-\frac1{16}(x-1)^5(x+5)/x^6$ by \ref{I:U}, and a general $s$ gives the unramified algebras (\cref{lem:chartU}); at $(d,w)=(0,-\frac34)$, where also $E=0$, $s$ near $\infty$ gives $2^3$ (\cref{lem:chartY}). At $d=1$ the cover degenerates, as $N=\vartheta_1(x^2-1)^3$ by \ref{I:one}: a unit $s\not\equiv\vartheta_1$ gives $3A$, and $s$ near $\infty$ gives $3B$ (\cref{lem:chartA1,lem:chartB1}). On $\mathcal G_1=0$, where $r_0=0$, the value $-r_0/r_1$ meets $0$ and $N$ has a fourfold zero at $1$ by \ref{I:F1}; $s$ near $0$ gives $41^2$ (\cref{lem:chartF1}). At $(d,w)=(4,-\frac85)$ the zero $x=-2$ of $N$ meets the pole $-\sqrt d$ by \ref{I:F3}, so that $-2$ is a root of every fibre, and $s$ near $\infty$ gives $321$ (\cref{lem:chartF3}). The charts use the following specialisations of \eqref{eq:N}, which are polynomial identities.
\begin{enumerate}[label=\textup{(I\arabic*)},ref=\textup{(I\arabic*)},leftmargin=2.8em,series=ids]
\item\label{I:D} On $d=w+2$: $N=c_D(x-1)^4(x+2)^2$ with $c_D=-(w-8)^2(w+1)^4$, and $B=3(w+1)$, $E=(w-8)(w+1)^2$, $\Delta=-E$. With $d=w+2+a$, the value $N(-2)$ is divisible by $a^2$ in $\Z[w,a]$.
\item\label{I:E} On $d=-2w-1$: $N=c_E(x-1)^5(x+5)$ with $c_E=-4(w+1)^6$, and $A=-3(w+1)$, $E=4(w+1)^3$, $\Delta=2(w+1)^3$.
\item\label{I:one} On $d=1$: $N=\vartheta_1(x^2-1)^3$ with $\vartheta_1=-2(w+1)^5$, and $A=-(w+1)$, $B=2(w+1)$, $E=-4(w+1)^2$, $\Delta=4(w+1)^2$. Moreover $\vartheta_2:=(\partial N/\partial d)(x=-1,d=1)=-96(w-1)^2(w+1)^3$.
\item\label{I:U} At $(d,w)=(0,-\tfrac12)$: $N=-\tfrac1{16}(x-1)^5(x+5)$ and $(A,B,E,\Delta)=(-\tfrac32,0,\tfrac12,\tfrac14)$.
\item\label{I:C} On $w=1$: $\disc_xQ=D_1h_1^2$, $\disc_xR=D_2h_2^2$ and $\Res_x(Q,P)\Res_x(Q,R)=D_3h_3^2$, with
\[
\begin{aligned}
D_1&=4d^3-3d^2+50d-35, & h_1&=d+3,\\
D_2&=d^5+4d^4-54d^3-60d^2-27d-56, & h_2&=2d^3-10d^2+14d-6,\\
D_3&=d^6-6d^5-d^4-100d^3+31d^2+10d+65,
\end{aligned}
\]
\[
h_3=3d^7-63d^6+291d^5+729d^4-3135d^3-1605d^2+2457d+1323;
\]
here $D_2=(d^2-5d-8)(d^3+9d^2-d+7)$ and $D_3=(d-1)(d^2+2d+13)(d^3-7d^2-5d-5)$. The product $\mathfrak B$ of \cref{lem:chartC} below is, on $w=1$ and up to sign, $36$ times a product of positive powers of
\[
\begin{gathered}
d-3,\quad d-1,\quad d+3,\quad d^2-10d-7,\quad d^2-5d-8,\quad d^2+2d+13,\\
d^3-7d^2-5d-5,\quad d^3+9d^2-d+7,\quad 4d^3-3d^2+50d-35;
\end{gathered}
\]
so its content is $2^2\cdot3^2$, and each of its irreducible factors divides $D_1D_2D_3$ or $(d-3)(d+3)(d^2-10d-7)$. Finally $\disc_d(D_1D_2D_3)$ has the prime factors $2$, $3$, $5$, $7$, $17$, $19$, $41$ and $89$, and the leading coefficient of $D_1D_2D_3$ is $4$.
\end{enumerate}

\subsection{A Chebotarev bound for covers of the line} Five of the charts (\cref{tab:plan}) need an $\F_p$-point with prescribed Frobenius on a cover of the line. We use the following form of the Chebotarev density theorem for function fields, which we deduce from the Hasse--Weil bound \cite{Weil48}, in the form $|\#X(\F_q)-(q+1)|\le2g\sqrt q$ for a projective, geometrically irreducible, non-singular curve $X$ of genus $g$ over $\F_q$.

\begin{lemma}\label{lem:cheb}
Let $Z$ be a smooth projective geometrically irreducible curve of genus $g$ over $\F_q$, $G$ a finite group of $\F_q$-automorphisms of $Z$ with $Z/G\cong\mathbb P^1_{\F_q}$, and $Z^{\mathrm{ram}}$ the set of points of $Z(\overline{\F}_q)$ with non-trivial stabiliser in $G$. For $t\in\mathbb P^1(\F_q)$ not a branch point and $z$ over $t$, let $\gamma_z\in G$ be the element with $\mathrm{Fr}(z)=\gamma_zz$, where $\mathrm{Fr}$ is the $q$-th power Frobenius; the $\gamma_z$ for $z$ over $t$ form a conjugacy class $\mathrm{Frob}_t$. Then for every $\tau_0\in G$,
\[
\#\{t\in\mathbb P^1(\F_q)\text{ not a branch point}:\tau_0\in\mathrm{Frob}_t\}\ \ge\ \frac{q+1-2g\sqrt q-\#Z^{\mathrm{ram}}}{|C_G(\tau_0)|}.
\]
\end{lemma}

\begin{proof}
$G$ acts simply transitively on an unramified fibre and commutes with $\mathrm{Fr}$, so $\gamma_z$ exists and is unique, and $\gamma_{hz}=h\gamma_zh^{-1}$. Let $e$ be the order of $\tau_0$ and let $Z_{\tau_0}$ be the twist of $Z$ by the cocycle of $\Gal(\F_{q^e}/\F_q)$ that sends the Frobenius to $\tau_0^{-1}$ \cite[Def.~4.5.1, Thm.~4.5.2]{Poonen17}. It is a smooth projective geometrically irreducible curve of genus $g$ over $\F_q$, and its $\F_q$-points are the $z\in Z(\overline\F_q)$ with $\mathrm{Fr}(z)=\tau_0z$. Such a $z$ lies over a point of $\mathbb P^1(\F_q)$. If its stabiliser is trivial, it lies over a non-branch point $t$ with $\tau_0=\gamma_z\in\mathrm{Frob}_t$; conversely, over such a $t$ the points $z$ with $\gamma_z=\tau_0$ are the $hz_0$ with $h\in C_G(\tau_0)$. Hence $q+1-2g\sqrt q\le\#Z_{\tau_0}(\F_q)\le|C_G(\tau_0)|\cdot\#\{t\}+\#Z^{\mathrm{ram}}$.
\end{proof}

\subsection{Square discriminant}

\begin{lemma}[inertia $4A$]\label{lem:chartD}
Let $w\in\Zp$ with $(w+1)(w-8)(w-2)\in\Zp^\times$, $d=w+2+a$ with $a\in p\Zp\smallsetminus\{0\}$, and $v(s)=1$. Then $b$ is admissible and
\[
L_b\cong\Qp\Big(\sqrt[4]{\tfrac{s}{9(w-8)^2(w+1)}}\Big)\oplus\Qp\big(\sqrt{s(w-2)}\big);
\]
its discriminant has the class of $(w+1)(2-w)$.
\end{lemma}

\begin{proof}
By \ref{I:D}, $\bar g_b=\bar c_D(x-1)^4(x+2)^2$ with $\bar c_D\ne0$, and $1\not\equiv-2$. At the centre $1$: by \cref{prop:N}~(a), $g_b(1+y)=y^3C(1+y)-s\,(2y+y^2+1-d)^3$, so $c_0=-s(1-d)^3$ with $1-d=-(w+1)-a$ a unit, $m=1$, and $c_4\equiv9c_D$; by \cref{cor:kummer}~(a) the cluster is $\Qp(\sqrt[4]{-c_0/c_4})$, and $-c_0/c_4\equiv-s(w+1)^3/(9c_D)=s/(9(w-8)^2(w+1))$ up to a factor in $1+p\Zp$. At the centre $-2$: $c_0=N(-2)-s(4-d)^3$ with $v(N(-2))\ge2$ by \ref{I:D} and $4-d=2-w-a$ a unit, so $m=1$ and $c_0\equiv-s(2-w)^3\bmod p^2$, while $c_2\equiv81c_D$; the cluster is $\Qp(\sqrt{s(2-w)^3/(81c_D)})=\Qp(\sqrt{s(w-2)})$, as $-c_D$ is a square. With $\disc(T^4-c)=-256c^3$ and $\disc(T^2-c')=4c'$ the discriminant has the class of $-s(w+1)\cdot s(w-2)$. Finally $A=a\ne0$, and $B,E,\Delta$ are units by \ref{I:D}.
\end{proof}

\begin{lemma}[inertia of order $5$]\label{lem:chartE}
Let $w\in\Zp$ with $w+1\in\Zp^\times$, $d=-2w-1+a$ with $a\in p\Zp\smallsetminus\{0\}$, and $v(s)=1$. Then $b$ is admissible and $L_b\cong\Qp\big(\sqrt[5]{-s/(3(w+1)^3)}\big)\oplus\Qp$; its discriminant has the class of $5$.
\end{lemma}

\begin{proof}
By \ref{I:E}, $\bar g_b=\bar c_E(x-1)^5(x+5)$ and $1\not\equiv-5$; the simple root gives $\Qp$. At the centre $1$: $c_0=-s(1-d)^3$ with $1-d=2(w+1)-a$, $m=1$, and $c_5\equiv6c_E$, so $-c_0/c_5\equiv8s(w+1)^3/(6c_E)=-s/(3(w+1)^3)$. The discriminant of $T^5-c$ is $5^5c^4$. Finally $B=a\ne0$, and $A,E,\Delta$ are units by \ref{I:E}.
\end{proof}

\begin{lemma}[inertia $3A$]\label{lem:chartA1}
Let $w\in\Zp$ with $(w+1)(w-1)\in\Zp^\times$, $d=1+\varepsilon$ with $v(\varepsilon)=1$, and $s\in\Zp^\times$ with $s\not\equiv\vartheta_1(w)$. Then $b$ is admissible and
\[
L_b\cong\Qp\Big(\sqrt[3]{\tfrac{\varepsilon\,\vartheta_2(w)}{8(\vartheta_1(w)-s)}}\Big)\oplus L',
\]
where $L'$ is unramified with residue algebra $\Fp[\rho]/(\rho^3-\bar\vartheta_1/\bar s)$.
\end{lemma}

\begin{proof}
By \ref{I:one}, $\bar g_b=(\bar\vartheta_1-\bar s)(x^2-1)^3$. At the centre $-1$: $c_0=N(-1)-s(1-d)^3=\varepsilon\vartheta_2+O(\varepsilon^2)+s\varepsilon^3$, so $m=1$ and $c_0\equiv\varepsilon\vartheta_2\bmod p^2$, while $c_3\equiv-8(\vartheta_1-s)$; \cref{cor:kummer}~(a) gives the cubic field. At the centre $1$: $g_b(1+y)=y^3C(1+y)-s(y^2+2y-\varepsilon)^3$, and the coefficient of $y^k$ in $(y^2+2y-\varepsilon)^3$ has valuation at least $3-k$ for $k\le3$; so \cref{cor:kummer}~(b) applies with $\mu=1$ and the polynomial $r(Y)=C(1)Y^3-s(2Y-\bar\varepsilon)^3$, where $\bar\varepsilon=\varepsilon/p\bmod p$ and $C(1)\equiv8\vartheta_1$ because $C=\vartheta_1(x+1)^3$ on $d=1$. Its leading coefficient is $8(\bar\vartheta_1-\bar s)\ne0$ and $r(0)\ne0$, and $Y\mapsto\rho=1-\bar\varepsilon/(2Y)$ is a bijection, commuting with Frobenius, from its roots onto the roots of $\rho^3=\bar\vartheta_1/\bar s$, which are distinct as $p\ne3$. Finally $ABE\Delta$ is a unit by \ref{I:one}.
\end{proof}

\begin{lemma}[inertia $3B$]\label{lem:chartB1}
Let $w\in\Zp$ with $(w+1)(w-1)\in\Zp^\times$, $d=1+\varepsilon$ with $v(\varepsilon)=1$, and $s=1/\alpha$ with $v(\alpha)=1$. Then $b$ is admissible and
\[
L_b\cong\Qp\big(\sqrt[3]{\alpha\,\vartheta_1(w)}\big)\oplus\Qp\big(\sqrt[3]{\alpha\,\varepsilon\,\vartheta_2(w)}\big).
\]
\end{lemma}

\begin{proof}
$L_b$ is defined by $\alpha g_b=\alpha N-P^3$, whose reduction is $-(x^2-1)^3$. The element $d$ is a square in $\Zp$; let $\sqrt d\equiv1$. At the centre $\sqrt d$: $P(\sqrt d+y)=y(y+2\sqrt d)$, so $c_3\equiv-8$, and for $k\le2$, $c_k=\alpha\cdot[y^k]N(\sqrt d+y)$. By \cref{prop:N}~(a), $N(\sqrt d+y)=(\sqrt d-1+y)^3C(\sqrt d+y)$ with $v(\sqrt d-1)=1$ and $C(\sqrt d)\equiv8\vartheta_1$ a unit, so $v(c_0)=4$, $v(c_1)\ge3$, $v(c_2)\ge2$; the hypothesis of \cref{cor:kummer}~(a) holds with $m=4$, and $-c_0/c_3\equiv\alpha(\sqrt d-1)^3\vartheta_1$ up to a factor in $1+p\Zp$. At the centre $-\sqrt d$: $c_3\equiv8$, and $N(-\sqrt d)=\varepsilon\vartheta_2+O(\varepsilon^2)$ by Taylor expansion in $d$ at $d=1$, because $N$ and $\partial N/\partial x$ vanish at $(x,d)=(-1,1)$ by \ref{I:one}; so $v(c_0)=2$ and $c_0\equiv\alpha\varepsilon\vartheta_2\bmod p^3$, while $v(c_1)\ge2$ and $v(c_2)\ge1$. So $m=2$ and the cluster is $\Qp(\sqrt[3]{-\alpha\varepsilon\vartheta_2/8})=\Qp(\sqrt[3]{\alpha\varepsilon\vartheta_2})$. Finally $ABE\Delta$ is a unit by \ref{I:one}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}[inertia $2A$]\label{lem:chartC}
Let $(d,w)\in\Zp^2$ be such that
\[
\mathfrak B=A\,B\,E\cdot\lead_x(Q)\cdot\lead_x(R)\cdot\disc_x(Q)\cdot\disc_x(R)\cdot\Res_x(Q,P)\cdot\Res_x(Q,R)
\]
is a unit (recall $\lead_x(Q)=\Delta$), and let $s=-A^4B^5/E^2+\beta$ with $v(\beta)=1$. Then $b$ is admissible and $L_b\cong L_R\oplus L_Q$, where $L_R$ is unramified with residue algebra $\Fp[x]/(\bar R)$, and
\begin{itemize}
\item if $\disc_x(Q)$ is a square mod $p$, $L_Q=\Qp(\sqrt{\beta P(\varrho_1)R(\varrho_1)})\oplus\Qp(\sqrt{\beta P(\varrho_2)R(\varrho_2)})$, where $\varrho_1,\varrho_2\in\Zp$ are the roots of $Q$;
\item otherwise $L_Q=\Q_{p^2}(\sqrt{\beta P(\varrho)R(\varrho)})$, a ramified quadratic extension of $\Q_{p^2}$, where $\varrho\in\Z_{p^2}$ is a root of $Q$.
\end{itemize}
In both cases $\prod_{\varrho}P(\varrho)R(\varrho)=\Res_x(Q,P)\Res_x(Q,R)/\Delta^4$, and $\disc L_b$ has the class of $\disc_x(R)\cdot\Res_x(Q,P)\cdot\Res_x(Q,R)$.
\end{lemma}

\begin{proof}
By \cref{prop:N}~(c), $E^2g_b=Q^2R-\beta E^2P^3$, whose reduction $\bar Q^2\bar R$ has degree $6$; the roots of $\bar Q$ are double, those of $\bar R$ simple, and all are distinct. \Cref{lem:hensel} gives $L_R$ from the simple roots. At a root $\varrho$ of $Q$ in $\Z_{p^f}$ ($f=1$ or $2$): $c_0=-\beta E^2P(\varrho)^3$ has valuation $1$, because $E$ and $P(\varrho)$ are units ($\Res_x(Q,P)$ is a unit), and $c_2\equiv Q'(\varrho)^2R(\varrho)$ is a unit; by \cref{cor:kummer}~(a) the cluster is $\Q_{p^f}(\sqrt{-c_0/c_2})=\Q_{p^f}(\sqrt{\beta P(\varrho)R(\varrho)})$, since $-c_0/c_2\equiv\beta P(\varrho)R(\varrho)\cdot\big(EP(\varrho)/(Q'(\varrho)R(\varrho))\big)^2$. For the discriminant: for $f=1$ the two quadratic fields contribute $\beta^2\prod_iP(\varrho_i)R(\varrho_i)$, and for $f=2$, $\disc(\Q_{p^2}(\sqrt\vartheta)/\Qp)=\disc(\Q_{p^2})^2N(4\vartheta)$ has the class of $N(\vartheta)$.
\end{proof}

\begin{corollary}\label{cor:chartC}
At a point as in \cref{lem:chartC} write $(\chi_1,\chi_2,\chi_3)$ for the Legendre symbols of $\disc_xQ$, $\disc_xR$ and $\Res_x(Q,P)\Res_x(Q,R)$. As $\beta$ runs over $p\Zp^\times$, the fibre algebras are:
\begin{itemize}
\item for $(+,+,+)$: $\Qp^2\oplus\Qp(\sqrt{p\eta})^2$, both classes of $\eta$; for $(+,-,-)$: $\Q_{p^2}\oplus\Qp(\sqrt p)\oplus\Qp(\sqrt{p\eta_-})$; for $(-,+,+)$: $\Qp^2\oplus\Q_{p^2}(\sqrt p)$; for $(-,-,-)$: $\Q_{p^2}\oplus\Q_{p^2}(\sqrt{p\gamma_-})$;
\item for $(+,+,-)$: $\Qp^2\oplus\Qp(\sqrt p)\oplus\Qp(\sqrt{p\eta_-})$; for $(+,-,+)$: $\Q_{p^2}\oplus\Qp(\sqrt{p\eta})^2$, both classes of $\eta$; for $(-,+,-)$: $\Qp^2\oplus\Q_{p^2}(\sqrt{p\gamma_-})$; for $(-,-,+)$: $\Q_{p^2}\oplus\Q_{p^2}(\sqrt p)$.
\end{itemize}
The four patterns of the first item give the five algebras of \cref{prop:types}~(a) with inertia $2A$, and those of the second item the five of \cref{prop:types}~(b). On the line $w=1$, at every $t\in\Fp$ with $D_1D_2D_3(t)\ne0$ and $(t-3)(t+3)(t^2-10t-7)\ne0$, we have $\mathfrak B(t,1)\ne0$ and $\chi_i=\leg{D_i(t)}$.
\end{corollary}

\begin{proof}
The residue algebra of $L_R$ is $\Fp^2$ or $\F_{p^2}$ according to $\chi_2$. When $\chi_1=+$, the two fields $\Qp(\sqrt{\beta P(\varrho_i)R(\varrho_i)})$ are equal or not according to $\chi_3$; when $\chi_1=-$, the norm of $P(\varrho)R(\varrho)$ has the class given by $\chi_3$. The last sentence is \ref{I:C}.
\end{proof}

\begin{lemma}[no inertia]\label{lem:chartU}
Let $d\in p\Zp$ and $w\in-\frac12+p\Zp$ with $B=d+2w+1\ne0$, let $\lambda\in\Fp\smallsetminus\{0,1\}$, and let $s\in\Zp$ with $s\equiv-\lambda/16\bmod p$. If $\psi_\lambda=(x-1)^5(x+5)-\lambda x^6\in\Fp[x]$ is separable, then $b$ is admissible and $L_b$ is unramified with residue algebra $\Fp[x]/(\psi_\lambda)$.
\end{lemma}

\begin{proof}
By \ref{I:U}, $\bar g_b=-\frac1{16}\psi_\lambda$, of degree $6$ as $\lambda\ne1$; apply \cref{lem:hensel}. $A$, $E$, $\Delta$ are units by \ref{I:U}.
\end{proof}

\begin{proposition}\label{prop:U}
Let $p\ge7$ and $\phi=(x-1)^5(x+5)/x^6$ over $\Fp$.
\begin{enumerate}
\item $\phi$ is tamely ramified and branched exactly over $0$, $1$, $\infty$, with ramification types $(5,1)$, $(2,1^4)$, $(6)$.
\item Its geometric monodromy group is $S_6$, and the Galois closure is a geometrically irreducible curve $Z$ of genus $49$ with $G=S_6$ and $\#Z^{\mathrm{ram}}=624$.
\item For $\lambda\in\Fp\smallsetminus\{0,1\}$ the polynomial $\psi_\lambda$ is separable, and the degrees of its irreducible factors are the cycle type of $\mathrm{Frob}_\lambda$.
\item If $p\ge10831$, then for each of the eleven cycle types of $S_6$ there is $\lambda\in\Fp\smallsetminus\{0,1\}$ such that $\psi_\lambda$ has that factorisation type.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The derivative of $\phi$ is $30(x-1)^4/x^7$, so the finite critical points are $x=1$ (index $5$, value $0$) and the pole $x=0$ (index $6$); at $x=\infty$, $\phi-1=(-15x^4+\dotsb)/x^6$ vanishes to order exactly $2$, as $p\nmid15$. The indices are prime to $p$, and $2\cdot6-2=4+5+1$ leaves no other ramification.
(b) The geometric monodromy group is transitive and generated by its inertia groups, since the fixed field of the subgroup they generate is unramified over $\overline\F_p(s)$, hence trivial by the Riemann--Hurwitz formula. The inertia groups are cyclic, generated by elements of cycle types $(5,1)$, $(2,1^4)$ and $(6)$. A transitive group of degree $6$ containing a $5$-cycle is $2$-transitive, hence primitive; the relation ``$i=j$ or $(ij)\in G$'' is then a $G$-invariant equivalence relation with a non-trivial class, so it is everything, and $G$ contains all transpositions. The arithmetic monodromy group lies between the geometric one and $S_6$, so $\Fp$ is algebraically closed in the Galois closure. The tame Riemann--Hurwitz formula gives $2g-2=720(-2+\frac45+\frac12+\frac56)=96$, and $\#Z^{\mathrm{ram}}=720/5+720/2+720/6=624$.
(c) $\lambda$ is not a branch value and $\phi(0)=\infty$, $\phi(\infty)=1$, so the fibre over $\lambda$ consists of the six distinct roots of $\psi_\lambda$. With $H\subset G$ the stabiliser of a point of the fibre, the fibre is $H\backslash G$, on which $\mathrm{Fr}$ acts as right multiplication by $\gamma_z$.
(d) By \cref{lem:cheb} with $q=p$, $g=49$, $\#Z^{\mathrm{ram}}=624$, the number of $\lambda$ with $\mathrm{Frob}_\lambda$ of a given type is at least $(p+1-98\sqrt p-624)/|C(\tau_0)|$, and the points counted lie in $\Fp\smallsetminus\{0,1\}$. The function $p+1-98\sqrt p-624$ is increasing for $\sqrt p>49$, and is negative at $p=10799$ and positive at the next prime $10831$.
\end{proof}

\begin{proposition}\label{prop:C}
Let $p\ge2297$. For every $(\epsilon_1,\epsilon_2,\epsilon_3)\in\{\pm1\}^3$ there is $t\in\Fp$ with $\leg{D_i(t)}=\epsilon_i$ for $i=1,2,3$ and $(t-3)(t+3)(t^2-10t-7)\ne0$.
\end{proposition}

\begin{proof}
By \ref{I:C}, $p$ divides neither the discriminant nor the leading coefficient of $D_1D_2D_3$, so over $\overline\F_p$ the $D_i$ are squarefree and pairwise coprime, of degrees $3$, $5$, $6$. Let $\Omega=\Fp(d)(y_1,y_2,y_3)$ with $y_i^2=D_i(d)$. No product of a non-empty subset of the $D_i$ is a square in $\overline\F_p(d)$, so by Kummer theory $\Omega\otimes\overline\F_p$ is a field of degree $8$ over $\overline\F_p(d)$; thus $\Fp$ is algebraically closed in $\Omega$ and $G=\Gal(\Omega/\Fp(d))=\{\pm1\}^3$. Let $Z$ be the curve of $\Omega$. The branch points are the $14$ roots of $D_1D_2D_3$ and $\infty$ (as $\deg D_1$ is odd), with inertia of order $2$, so $\#Z^{\mathrm{ram}}=15\cdot4=60$ and $2g-2=8\cdot(-2)+60$, $g=23$. At $t\in\Fp$ with $D_1D_2D_3(t)\ne0$, $\mathrm{Fr}(y_i)=D_i(t)^{(p-1)/2}y_i$, so $\mathrm{Frob}_t=\big(\leg{D_1(t)},\leg{D_2(t)},\leg{D_3(t)}\big)$. By \cref{lem:cheb} each pattern occurs at least $(p+1-46\sqrt p-60)/8$ times, at points of $\Fp$, of which at most $4$ are roots of $(t-3)(t+3)(t^2-10t-7)$; and $(p+1-46\sqrt p-60)/8>4$ for $p\ge2297$, the left side being increasing for $\sqrt p>23$.
\end{proof}

\begin{theorem}\label{thm:sq}
Let $p\ge7$ and let $L$ be a sextic étale algebra over $\Qp$ with square discriminant. If the inertia of $L$ is of class $4A$, $5$, $3A$ or $3B$, or of class $2A$ and $p\ge2297$, or if $p\ge10831$, then $L\cong L_b$ for an admissible $b\in\Qp^3$.
\end{theorem}

\begin{proof}
We go through \cref{prop:types}~(a); $\eta$, $\eta_1$, $\eta_2$ are units of $\Zp$.
\emph{$4A$.} In \cref{lem:chartD} take $w=\frac12$, so that $(w+1)(w-8)(w-2)=\frac{135}8$ and $(w+1)(2-w)=\frac94$, $d=\frac52+p$ and $s=6075p\eta/8$: the fibre is $\Qp(\sqrt[4]{p\eta})\oplus\Qp(\sqrt{-p\eta})$, as $6075\cdot3=135^2$.
\emph{$5$} ($p\equiv\pm1\bmod5$). In \cref{lem:chartE} take $(d,w,s)=(-1+p,0,-3p\eta)$: the fibre is $\Qp(\sqrt[5]{p\eta})\oplus\Qp$.
\emph{$3A$.} In \cref{lem:chartA1} take $w=0$, so $\vartheta_1=-2$ and $\vartheta_2=-96$. If $p\equiv1\bmod3$, choose $\varkappa\in\Fp^\times\smallsetminus\{1\}$ a cube, or a non-cube (there are $(p-1)/3\ge2$ cubes), $s$ with $\bar s=-2/\varkappa$, and $\varepsilon=p\eta(s+2)/12$: the fibre is $\Qp(\sqrt[3]{p\eta})\oplus\Qp^3$ or $\Qp(\sqrt[3]{p\eta})\oplus\Q_{p^3}$. If $p\equiv2\bmod3$, every $s$ with $\bar s\ne0,-2$, with any $\varepsilon$ of valuation $1$, gives $\rho^3=\varkappa$ with exactly one root in $\Fp$, and the fibre is $\Qp(\sqrt[3]p)\oplus\Qp\oplus\Q_{p^2}$, as every unit of $\Zp$ is a cube.
\emph{$3B$.} In \cref{lem:chartB1} take $w=0$, $\alpha=-p\eta_1/2$ and $\varepsilon=-p\eta_2^2/(96\alpha/p)$: then $\alpha\vartheta_1=p\eta_1$ and $\alpha\varepsilon\vartheta_2=p^2\eta_2^2$, and $\Qp(\sqrt[3]{p^2\eta_2^2})=\Qp(\sqrt[3]{p\eta_2})$.
\emph{$2A$}, $p\ge2297$. \Cref{prop:C} gives $t\in\Fp$ for each of the four patterns with $\epsilon_3=\epsilon_2$; at $(d,w)=(t,1)$, with $t$ lifted to $\Zp$, \cref{cor:chartC} gives all five algebras.
\emph{$\sigma=1$}, $p\ge10831$. \Cref{prop:U}~(d) gives $\lambda$ for each even cycle type, and \cref{lem:chartU} at $(d,w)=(p,-\frac12)$, where $B=p\ne0$, gives the six unramified algebras.
\end{proof}

\subsection{Discriminant a non-square unit}
Here we use the line $w=0$, on which the following identities hold.
\begin{enumerate}[resume*=ids]
\item\label{I:w0} On $w=0$: $(A,B,E,\Delta)=(d-2,\,d+1,\,-4d,\,d^2+d+2)$; $\disc_xC=k_Ah_A^2$ with $k_A=3d(d^3-7d^2-12)(3d^3+3d^2-4)$ and $h_A=6(d-2)^2(d-1)d^2(d+1)$; ${\lead_x(C)=-d(3d^3+3d^2-4)}$; $C(1)=4d(d-2)(d+1)^2(3d-2)$; $\disc_d(k_A)$ has the prime factors $2$, $3$ and $53$. Writing $d=r^2$, $N(r)=-8(d-1)d^2\,r\,(6r+\Theta)$ with $\Theta=d^2-5d-2$, and $\Theta^2-36d=(d-1)^2(d^2-8d+4)$, so that
\[
N(r)N(-r)=\Res_x(N,P)=-64(d-1)^4d^5(d^2-8d+4).
\]
\end{enumerate}

\begin{lemma}\label{lem:plainA}
Let $(d,w)\in\Zp^2$ with $ABE\Delta\cdot(d-1)\cdot C(1)\cdot\disc_x(C)\cdot\lead_x(C)\in\Zp^\times$, and $v(s)=1$. Then $b$ is admissible and $L_b\cong\Qp\big(\sqrt[3]{s/C(1)}\big)\oplus L_C$, where $L_C$ is unramified with residue algebra $\Fp[x]/(\bar C)$.
\end{lemma}

\begin{proof}
$\bar g_b=(x-1)^3\bar C$ with $\bar C$ separable of degree $3$ and $\bar C(1)\ne0$. At the centre $1$, $c_0=-s(1-d)^3$, $m=1$ and $c_3\equiv C(1)$; the cluster is $\Qp(\sqrt[3]{s(1-d)^3/C(1)})$ by \cref{cor:kummer}~(a).
\end{proof}

\begin{lemma}\label{lem:plainB}
Let $(d,w)\in\Zp^2$ with $d$ a non-square unit and $ABE\Delta\cdot\Res_x(N,P)\in\Zp^\times$, and let $s=1/\alpha$ with $v(\alpha)=1$. Then $b$ is admissible and $L_b\cong\Q_{p^2}\big(\sqrt[3]{\alpha N(\sqrt d)/(8d\sqrt d)}\big)$, a totally ramified cubic extension of $\Q_{p^2}=\Qp(\sqrt d)$.
\end{lemma}

\begin{proof}
$L_b$ is defined by $\alpha g_b=\alpha N-P^3\equiv-P^3$, and $P$ is irreducible mod $p$: one cluster with $f=2$ and $e=3$, centre $\sqrt d\in\Z_{p^2}$. As $P(\sqrt d+y)=y(y+2\sqrt d)$, $c_3\equiv-8d\sqrt d$, and $c_0=\alpha N(\sqrt d)$ has valuation $1$. Apply \cref{cor:kummer}~(a) with $m=1$.
\end{proof}

\begin{proposition}\label{prop:cubic}
Let $p\ge1373$. For each of the factorisation types $(1,1,1)$, $(1,2)$, $(3)$ there is $t\in\Fp$ such that the hypotheses of \cref{lem:plainA} hold at $(d,w)=(t,0)$ and $\bar C$ has that type there.
\end{proposition}

\begin{proof}
Work over $\Fp(d)$ with $w=0$. By \ref{I:one} and \ref{I:w0}, $C(-1+y)$ is Eisenstein at the place $d=1$: at $d=1$ it equals $\vartheta_1(0)y^3=-2y^3$, and its constant term $C(-1)$ vanishes to order exactly $1$ there, as $\vartheta_2(0)=-96\ne0$. So $C$ is irreducible over $\overline\F_p(d)$. Its discriminant $k_Ah_A^2$ is not a square in $\overline\F_p(d)$, because $k_A$ is squarefree of odd degree $7$ for $p\nmid2\cdot3\cdot53$. So the geometric, and hence the arithmetic, Galois group of $C$ over $\Fp(d)$ is $S_3$; let $Z$ be the curve of its splitting field, $G=S_3$. The branch points lie among the at most $10$ roots of $\disc_x(C)\lead_x(C)$ (namely $0$, $1$, $2$, $-1$ and the roots of the two cubic factors) and $\infty$, and $\infty$ is one, since $k_A$ has odd degree; there are $r\le11$ of them, with cyclic inertia of order $2$ or $3$. Hence $2g-2\le-12+4r$ and $\#Z^{\mathrm{ram}}\le3r$, so $g\le17$ and $\#Z^{\mathrm{ram}}\le33$. At $t\in\Fp$ outside these points, $\bar C$ is separable of degree $3$ at $(t,0)$ and its factorisation type is the cycle type of $\mathrm{Frob}_t$. By \cref{lem:cheb} each type occurs at least $(p+1-34\sqrt p-33)/6$ times; the hypotheses of \cref{lem:plainA} fail at no more than $13$ points of $\Fp$ (the roots of $d(d-2)(d+1)(d-1)(d^2+d+2)(3d-2)$ and of the two cubics), and $p+1-34\sqrt p-33-6\cdot13>0$ for $p\ge1373$.
\end{proof}

\begin{proposition}\label{prop:cube}
Let $p\equiv2\bmod3$, $p\ge227$, and put $a(d)=2(\Theta^2+36d)/\big((d-1)^2(d^2-8d+4)\big)$ and $\Phi_d(X)=X^3-3X-a(d)$.
\begin{enumerate}
\item Let $t\in\Fp$ be a non-square with $t(t-1)(t-2)(t+1)(t^2+t+2)(t^2-8t+4)\Theta(t)\ne0$. The field of \cref{lem:plainB} at $(t,0)$ is $\Q_{p^2}(\sqrt[3]{p\gamma})$ with $\bar\gamma$ a cube in $\F_{p^2}$ if $\Phi_t$ splits completely over $\Fp$, and with $\bar\gamma$ a non-cube if $\Phi_t$ is irreducible.
\item Both cases occur.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \ref{I:w0}, $\alpha N(\sqrt t)/(8t\sqrt t)=-\alpha(t-1)t\,(\Theta(t)+6\sqrt t)$. Elements of $\Fp^\times$ are cubes, since $3\nmid p-1$; so $\bar\gamma$ is a cube if and only if $z=\Theta(t)+6\sqrt t\in\F_{p^2}$ is, if and only if $\xi=\bar z/z=z^{p-1}$ is a cube in the group $\mu_{p+1}$ of norm-one elements of $\F_{p^2}^\times$, which is cyclic of order $p+1$ (indeed $z^{(p^2-1)/3}=\xi^{(p+1)/3}$). Now $\xi+\xi^{-1}=\big((\Theta-6\sqrt t)^2+(\Theta+6\sqrt t)^2\big)/(\Theta^2-36t)=a(t)$, so the roots of $\Phi_t$ are the $\upsilon+\upsilon^{-1}$ with $\upsilon^3=\xi$. If $\xi=\upsilon^3$ with $\upsilon\in\mu_{p+1}$, the three roots are the traces of $\upsilon\zeta$, $\zeta\in\mu_3\subset\mu_{p+1}$, all in $\Fp$. Conversely a root $\rho\in\Fp$ gives $\upsilon$ with $\upsilon^2-\rho\upsilon+1=0$; then $\upsilon\notin\Fp$ (otherwise $\xi=\pm1$ and $a(t)=\pm2$, which happens only if $\Theta(t)=0$, because $\disc\Phi_t=27(4-a^2)=-3t\,\big(72\Theta(t)/((t-1)^2(t^2-8t+4))\big)^2$), so $\upsilon\in\F_{p^2}$ has conjugate $\upsilon^{-1}$, that is, $\upsilon\in\mu_{p+1}$. If $\xi$ is not a cube in $\mu_{p+1}$, then $\Phi_t$ has no root in $\Fp$, and as its discriminant is a non-zero square ($-3$ and $t$ are non-squares and $\Theta(t)\ne0$), it is irreducible.
(b) Over $\overline\F_p(r)$, $r^2=d$, the element $\xi=(\Theta-6r)/(\Theta+6r)$ is not a cube: $(\Theta-6r)(\Theta+6r)=(d-1)^2(d^2-8d+4)$, and at a point $r^\ast$ with $r^{\ast2}$ a root of $d^2-8d+4$ (a simple root, and $r^\ast\ne0$, as $p\nmid6$) exactly one of $\Theta\mp6r$ vanishes, to order $1$. So $\Phi$ has no root in $\overline\F_p(r)$ (a root would put a cube root of $\xi$ in an extension of degree at most $2$ of $\overline\F_p(r)$), and its discriminant $-3d\cdot(\ldots)^2$ is not a square in $\overline\F_p(d)$: the geometric Galois group of $\Phi$ over $\overline\F_p(d)$ is $S_3$. Its splitting field is $\overline\F_p(r)(\sqrt[3]{\xi})$, and the zeros and poles of $\xi$ lie over $d=1$ and the roots of $d^2-8d+4$; so it is ramified at most over $d=0,1,\infty$ and the two roots of $d^2-8d+4$; there are at most $5$ branch points, $g\le5$ and $\#Z^{\mathrm{ram}}\le15$; and $\infty$ is a branch point, since the splitting field contains $\overline\F_p(d)(\sqrt{-3d})$. By \cref{lem:cheb} for $\tau_0=1$ and for a $3$-cycle, each occurs as $\mathrm{Frob}_t$ for at least $(p+1-10\sqrt p-15)/6$ values $t\in\Fp$. For such $t$, $\mathrm{Frob}_t\in A_3$, so $-3t$ is a square and $t$ is a non-square. At most $10$ of them fail the conditions of (a), and $(p+1-10\sqrt p-15)/6>10$ for $p\ge227$, the function $p-10\sqrt p-74$ being increasing for $\sqrt p>5$, negative at $223$ and positive at $227$.
\end{proof}

\begin{theorem}\label{thm:nsq}
Let $p\ge7$ and let $L$ be a sextic étale algebra over $\Qp$ whose discriminant is a non-square unit times a square. If the inertia of $L$ is of class $4A$ or $5$, or of class $3B$ and $p\ge227$, or of class $3A$ and $p\ge1373$, or of class $2A$ and $p\ge2297$, or if $p\ge10831$, then $L\cong L_b$ for an admissible $b\in\Qp^3$.
\end{theorem}

\begin{proof}
We go through \cref{prop:types}~(b).
\emph{$4A$.} The quadratic polynomial $-(w+1)(w-2)$ takes non-square values at $(p-2+\leg{-1})/2\ge2$ residues $w$, so there is $w\in\Z$ with $(w+1)(2-w)$ a non-square unit and $w\not\equiv8$. In \cref{lem:chartD} take $d=w+2+p$ and $s=9(w-8)^2(w+1)p\eta$: the fibre is $\Qp(\sqrt[4]{p\eta})\oplus\Qp(\sqrt{(w+1)(w-2)p\eta})$, and $-\eta\cdot(w+1)(w-2)\eta$ is a non-square.
\emph{$5$} ($p\equiv\pm2\bmod5$). \Cref{lem:chartE} at $(d,w,s)=(-1+p,0,-3p)$ gives $\Qp(\sqrt[5]p)\oplus\Qp$; its discriminant has the class of $5$, a non-square.
\emph{$3A$}, $p\ge1373$. \Cref{lem:plainA,prop:cubic}: if $p\equiv1\bmod3$, the type $(1,2)$ and the three classes of $s/p$ modulo cubes; if $p\equiv2\bmod3$, the types $(1,1,1)$ and $(3)$.
\emph{$3B$}. If $p\equiv1\bmod3$, take $w=0$ and a non-square $t\in\Fp$ outside the eight roots of $d(d-1)(d-2)(d+1)(d^2+d+2)(d^2-8d+4)$, which exists for $p\ge19$, and apply \cref{lem:plainB} at $(t,0)$: as $p\equiv1\bmod3$, the norm induces an isomorphism $\F_{p^2}^\times/\F_{p^2}^{\times3}\to\Fp^\times/\Fp^{\times3}$, the norm of $\bar\gamma$ contains the factor $(\alpha/p)^2$, and the Frobenius acts trivially on $\F_{p^2}^\times/\F_{p^2}^{\times3}$; so all three fields occur as $\alpha$ varies. If $p\equiv2\bmod3$, use \cref{prop:cube}.
\emph{$2A$}, $p\ge2297$. \Cref{cor:chartC,prop:C}, for the patterns with $\chi_2\ne\chi_3$.
\emph{$\sigma=1$}, $p\ge10831$. \Cref{prop:U}~(d) and \cref{lem:chartU} at $(d,w)=(p,-\frac12)$.
\end{proof}

\subsection{Discriminant of odd valuation}
Write $\Phi^{\mathrm{rev}}(y)=y^6\Phi(1/y)$ for a sextic $\Phi$. The charts use the following identities, in addition to \ref{I:D}.
\begin{enumerate}[resume*=ids]
\item\label{I:Z} $N_0|_{d=0}=5w^4(4w+3)$, and at $(d,w)=(p,-1)$, for $p$ an indeterminate, $A=B=p-1$, $E=-(p-1)^2$, $\Delta=(p-1)^2$.
\item\label{I:F3} At $(d,w)=(4,-\tfrac85)$: $N(-2)=0$, $N(2)=-2^93^6/5^5$, $N'(-2)=-2^63^{11}/5^5$, and $(A,B,E,\Delta)=(\tfrac{18}5,\tfrac95,-\tfrac{216}{25},\tfrac{54}{25})$.
\item\label{I:F1} $C(1)=2AB^2\mathcal G_1$, with $\mathcal G_1$ as in \cref{prop:disc}, and $\mathcal G_1=0$ on the rational curve $(d,w)=\big(80/(t^2-1),\,-8(t+11)/((t+1)(t+7))\big)$. On it, $N=(x-1)^4C_2$ with $C_2$ of degree $2$ in $x$, and
\[
\begin{aligned}
\lead_x(C_2)&=-384\,\tfrac{(t-9)^6(t+3)^2(t+9)^4}{(t-1)^4(t+1)^6(t+7)^5}, &
C_2(1)&=-1920\,\tfrac{(t-9)^7(t+3)^2(t+9)^4}{(t-1)^5(t+1)^6(t+7)^5},\\
\disc_x(C_2)&=1536^2\,\tfrac{(t-9)^{12}(t+3)^4(t+9)^9}{(t-1)^9(t+1)^{12}(t+7)^{10}}, &
1-d&=\tfrac{t^2-81}{t^2-1},
\end{aligned}
\]
and $ABE\Delta=-96(t-9)^9(t-3)(t+3)^3(t+9)^6/\big((t-1)^6(t+1)^8(t+7)^6\big)$.
\item\label{I:T} On $d=w+2$: $N_6=c_D$ and $N-N_6P^3=c_D\,G_4(x;w+2)$, where
\[
G_4(x;t)=(x^3-3x+2)^2-(x^2-t)^3=(3t-6)x^4+4x^3+(9-3t^2)x^2-12x+4+t^3,
\]
and $N_4+3dN_6=3c_Dw$. Moreover $\disc_xG_4=432(t-4)^3(t-1)^8(t+2)$, and $G_4(x(m);t(m))=0$ for
\[
x(m)=\frac{m^3+2}{m^3-1},\qquad t(m)=\frac{(m+2)(m^3+3m+2)}{(m^2+m+1)^2},
\]
with $t'(m)=-18m(m+1)/(m^2+m+1)^3$, $t-1=3(2m+1)/(m^2+m+1)^2$, $t-4=-3m^2(m^2+2m+3)/(m^2+m+1)^2$, $t+2=3(m+1)^2(m^2+2)/(m^2+m+1)^2$, and $t(m)=2$ at $m=1$.
\item\label{I:Y} At $(d,w)=(0,-\tfrac34)$: $(N_0,\dots,N_6)=(0,0,\tfrac{675}{512},-\tfrac{225}{64},\tfrac{675}{256},0,-\tfrac{225}{512})$ and $(A,B,E,\Delta)=(-\tfrac54,-\tfrac12,0,\tfrac5{16})$; there $\partial N_0/\partial d=-\tfrac{135}{512}$ and $\partial N_0/\partial w=\tfrac{405}{64}$.
\end{enumerate}

\begin{lemma}[inertia a $6$-cycle]\label{lem:chartZ}
Let $d\in p\Zp\smallsetminus\{0\}$ and $w\in\Zp$ with $w(4w+3)\in\Zp^\times$ and $ABE\Delta\ne0$, and let $s=1/\alpha$ with $v(\alpha)=1$. Then $b$ is admissible and $L_b\cong\Qp\big(\sqrt[6]{5\alpha w^4(4w+3)}\big)$.
\end{lemma}

\begin{proof}
$L_b$ is defined by $\alpha g_b=\alpha N-P^3$, which has unit leading coefficient and reduction $-x^6$. At the centre $0$, $c_0=\alpha N_0+d^3$ with $N_0\equiv5w^4(4w+3)\bmod p$ by \ref{I:Z}, so $m=1$, and $c_6\equiv-1$. By \cref{cor:kummer}~(a) the algebra is $\Qp(\sqrt[6]{-c_0/c_6})$, and $-c_0/c_6\equiv5\alpha w^4(4w+3)\bmod p^2$.
\end{proof}

\begin{lemma}[inertia of type $321$]\label{lem:chartF3}
Let $(d,w)=(4,-\frac85)$ and $s=1/\alpha$ with $v(\alpha)=1$. Then $b$ is admissible and $L_b\cong\Qp(\sqrt[3]{5\alpha})\oplus\Qp(\sqrt{15\alpha})\oplus\Qp$.
\end{lemma}

\begin{proof}
$\alpha g_b=\alpha N-(x^2-4)^3$ reduces to $-(x-2)^3(x+2)^3$. At the centre $2$: $P(2+y)=y(y+4)$, so $c_3\equiv-64$, and $c_0=\alpha N(2)$ has valuation $1$ by \ref{I:F3}; the cluster is $\Qp(\sqrt[3]{-2^33^6\alpha/5^5})=\Qp(\sqrt[3]{5\alpha})$. At $-2$: $\alpha g_b(-2)=\alpha N(-2)=0$, which gives the summand $\Qp$. The quotient $\alpha g_b/(x+2)$ reduces to $-(x-2)^3(x+2)^2$; at its centre $-2$ its expansion has constant term $\alpha N'(-2)$, of valuation $1$, and coefficient of $y^2$ congruent to $64$, so the cluster is $\Qp(\sqrt{3^{11}\alpha/5^5})=\Qp(\sqrt{15\alpha})$. Finally $ABE\Delta\ne0$ by \ref{I:F3}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}[inertia a $4$-cycle]\label{lem:chartF1}
Let $p\ge17$ and $t\in\Zp$ with $(t^2-1)(t+7)(t^2-81)(t^2-9)\in\Zp^\times$, $(d,w)=\big(80/(t^2-1),\,-8(t+11)/((t+1)(t+7))\big)$ and $v(s)=1$. Then $b$ is admissible and $L_b\cong\Qp\big(\sqrt[4]{s/((1-d)C_2(1))}\big)\oplus L'$, with $L'=\Qp^2$ if $(t-1)(t+9)$ is a square mod $p$ and $L'=\Q_{p^2}$ otherwise.
\end{lemma}

\begin{proof}
By \ref{I:F1}, $d,w\in\Zp$, $N=(x-1)^4C_2$, the elements $\lead_x(C_2)$, $C_2(1)$, $\disc_x(C_2)$, $1-d$ and $ABE\Delta$ are units, and $\disc_x(C_2)$ has the class of $(t-1)(t+9)$. So $\bar g_b=(x-1)^4\bar C_2$ with $\bar C_2$ separable of degree $2$ and prime to $x-1$, and its simple roots give $L'$. At the centre $1$, $c_0=-s(1-d)^3$ has valuation $1$ and $c_4\equiv C_2(1)$; the cluster is $\Qp(\sqrt[4]{s(1-d)^3/C_2(1)})$, and $(1-d)^4$ is a fourth power.
\end{proof}

\begin{lemma}[inertia a transposition]\label{lem:chartT}
Let $w\in\Zp$ with $w(w+1)(w-8)(w-2)(w+4)\in\Zp^\times$, $d=w+2+a$ with $a\in p\Zp\smallsetminus\{0\}$, and $s=N_6(d,w)+\beta$ with $v(\beta)=1$. Then $b$ is admissible and $L_b\cong\Qp(\sqrt{-3\beta w})\oplus L_G$, where $L_G$ is unramified with residue algebra $\Fp[x]/(G_4(x;\bar w+2))$.
\end{lemma}

\begin{proof}
$g_b=(N-N_6P^3)-\beta P^3$ has coefficient $-\beta$ at $x^6$, $0$ at $x^5$ (\cref{prop:N}~(b)), and $N_4+3dN_6+3d\beta$ at $x^4$. By \ref{I:D} and \ref{I:T}, $\bar g_b=\bar c_D\,G_4(x;\bar w+2)$, of degree $4$ with leading coefficient $3\bar c_D\bar w\ne0$, and separable since $\disc_xG_4(x;w+2)=432(w-2)^3(w+1)^8(w+4)$ is a unit. By \cref{lem:hensel} the four integral roots give $L_G$, and two roots have negative valuation. For $g_b^{\mathrm{rev}}$, whose reduction has the double root $0$, the coefficients of $1$, $y$, $y^2$ are $-\beta$, $0$ and a unit congruent to $3c_Dw$; by \cref{cor:kummer}~(a) the two roots give $\Qp(\sqrt{\beta/(3c_Dw)})=\Qp(\sqrt{-3\beta w})$, because $-c_D$ is a square. Finally $A=a\ne0$, and $B,E,\Delta$ are units by \ref{I:D}.
\end{proof}

\begin{proposition}\label{prop:quartic}
Let $p\ge173$. For each of the five cycle types of $S_4$ there is $t\in\Fp\smallsetminus\{1,4,-2,2,10\}$ such that $G_4(x;t)\in\Fp[x]$ is separable of degree $4$ with that factorisation type.
\end{proposition}

\begin{proof}
(a) By \ref{I:T}, the plane curve $G_4(x;t)=0$ is the image of the $m$-line under $m\mapsto(x(m),t(m))$, and this map is birational: the subfield $\Fp(x(m),t(m))$ of $\Fp(m)$ has index dividing $3$, as it contains $x(m)$, which generates $\Fp(m^3)$, and dividing $4=\deg t(m)$, so it is $\Fp(m)$; and $G_4$, of degree $4$ in $x$, is the minimal polynomial of $x(m)$ over $\Fp(t(m))$. For $t\in\Fp\smallsetminus\{1,4,-2,2\}$ the polynomial $G_4(\cdot;t)$ is separable of degree $4$ by \ref{I:T}, and the fibre of $m\mapsto t(m)$ over $t$ consists of four points $m\ne\infty$ with $m^3\ne1$ ($t(\infty)=1$, $t(1)=2$, and the other cube roots of $1$ are poles of $t(m)$). The map $m\mapsto x(m)$ sends the fibre onto the roots of $G_4(\cdot;t)$, injectively, since two points of the fibre with the same $x$ would give a singular point of the plane curve and hence a multiple root of $G_4(\cdot;t)$. The map commutes with Frobenius, so $G_4(\cdot;t)$ and the fibre have the same factorisation type.
(b) By \ref{I:T}, $m\mapsto t(m)$ is separable of degree $4$ and ramified exactly at $m=0$ and $m=-1$ (index $2$, values $4$ and $-2$), at the two roots of $m^2+m+1$ (index $2$, value $\infty$) and at $m=\infty$ (index $3$, value $1$, as $t-1$ vanishes to order $3$ there); the count $1+1+2+2=2\cdot4-2$ leaves nothing else. The ramification types are $(3,1)$ over $1$, $(2,1,1)$ over $4$ and $-2$, and $(2,2)$ over $\infty$, all tame.
(c) As in \cref{prop:U}~(b), the geometric monodromy group is a transitive subgroup of $S_4$ generated by its inertia groups; it contains a $3$-cycle and a transposition, so it is $S_4$, and so is the arithmetic one. The Galois closure $Z$ is geometrically irreducible, $2g-2=24(-2+\frac23+3\cdot\frac12)=4$, so $g=3$, and $\#Z^{\mathrm{ram}}=8+3\cdot12=44$.
(d) By \cref{lem:cheb}, every class of $S_4$ is $\mathrm{Frob}_t$ for at least $(p+1-6\sqrt p-44)/24$ values $t\in\Fp$ that are not branch points; at most two of them are $2$ or $10$, and $(p+1-6\sqrt p-44)/24>2$ if and only if $(\sqrt p-3)^2>100$, that is, $p>169$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}[inertia of type $2^3$]\label{lem:chartY}
Let $\delta_1,\delta_2\in\Zp$, $a\in\Zp^\times$, and $b=(p\delta_1,\,-\frac34+p\delta_2,\,1/(p^2a))$ with $E(p\delta_1,-\frac34+p\delta_2)\ne0$. Put
\[
\Lambda(X)=(X-\bar\delta_1)^3-\tfrac{675}{512}\,\bar aX-\bar a\bar n_0\in\Fp[X],\qquad n_0=-\tfrac{135}{512}\delta_1+\tfrac{405}{64}\delta_2.
\]
If $\Lambda$ is separable and $\Lambda(0)\ne0$, then $b$ is admissible and $L_b\cong\bigoplus_\rho\Q_{p^{\deg\rho}}\big(\sqrt{p\tilde X_\rho}\big)$, where $\rho$ runs over the irreducible factors of $\Lambda$ and $\tilde X_\rho$ lifts a root of $\rho$.
\end{lemma}

\begin{proof}
$L_b$ is defined by $p^2a\,g_b=p^2aN-(x^2-d)^3$, with reduction $-x^6$. By \ref{I:Y}, $N_0\equiv pn_0\bmod p^2$, $N_1\equiv0\bmod p$ and $N_2\equiv\frac{675}{512}\bmod p$. At the centre $0$, using $-(x^2-d)^3=-x^6+3dx^4-3d^2x^2+d^3$: $c_0\equiv p^3(an_0+\delta_1^3)\bmod p^4$, $v(c_1)\ge3$, $c_2\equiv p^2(\frac{675}{512}a-3\delta_1^2)\bmod p^3$, $v(c_3)\ge2$, $c_4\equiv3p\delta_1\bmod p^2$, $c_5=0$ and $c_6\equiv-1$. So every point $(k,v(c_k))$ lies on or above the segment from $(0,3)$ to $(6,0)$, and the polynomial attached to it in \cref{lem:newton} ($\nu=2$, $m=1$) is $-X^3+3\delta_1X^2+(\frac{675}{512}a-3\delta_1^2)X+an_0+\delta_1^3=-\Lambda(X)$. As $\Lambda(0)\ne0$, $v(c_0)=3$ and the Newton polygon is this one side; apply \cref{lem:newton}. Finally $A$, $B$, $\Delta$ are units by \ref{I:Y}, and $E\ne0$ by hypothesis.
\end{proof}

\begin{theorem}\label{thm:odd}
Let $p\ge11$ and let $L$ be a sextic étale algebra over $\Qp$ whose discriminant has odd valuation. If the inertia of $L$ is of type $6$, $321$ or $2^3$, or of type $41^2$ and $p\ge17$, or if $p\ge173$, then $L\cong L_b$ for an admissible $b\in\Qp^3$.
\end{theorem}

\begin{proof}
We go through \cref{prop:types}~(c); $\eta$, $\eta'$, $\eta_i$ are units of $\Zp$.
\emph{$6$.} \Cref{lem:chartZ} at $(d,w,s)=(p,-1,-5/(p\eta))$, where $ABE\Delta=-(p-1)^6\ne0$ by \ref{I:Z}: the fibre is $\Qp(\sqrt[6]{p\eta})$.
\emph{$321$.} For the algebra $\Qp(\sqrt[3]{p\eta})\oplus\Qp(\sqrt{p\eta'})\oplus\Qp$ we need a unit $\alpha/p$ congruent to $\eta/5$ modulo cubes and to $\eta'/15$ modulo squares; it exists because $\Fp^\times$ is cyclic and $\gcd(2,3)=1$. Apply \cref{lem:chartF3}.
\emph{$41^2$.} Since $\sum_{t\in\Fp}\leg{(t-1)(t+9)}=-1$, the value $(t-1)(t+9)$ is a non-zero square at $(p-3)/2$ residues and a non-square at $(p-1)/2$; at most five of these are among the other excluded residues $-1,-7,9,3,-3$ of \cref{lem:chartF1}, and $(p-3)/2>5$ as $p\ge17$. Take such an integer $t$ and $s=p\eta(1-d)C_2(1)$.
\emph{$2^3$.} Every monic separable cubic $X^3-e_1X^2+e_2X-e_3$ over $\Fp$ with $e_3\ne0$ and $e_1^2\ne3e_2$ is a $\Lambda$ of \cref{lem:chartY}: take $\bar\delta_1=e_1/3$, $\bar a=\frac{512}{675}(e_1^2/3-e_2)\ne0$, and $\bar\delta_2$ from $\bar a\bar n_0=e_3-\bar\delta_1^3$; and $E\ne0$ after moving $\delta_1,\delta_2$ within their residue classes, since $E$ is a non-zero polynomial. It remains to find such cubics with prescribed roots up to squares. For $\Q_{p^3}(\sqrt{p\gamma})$: there are $(p^3-p)/3$ irreducible monic cubics and at most $p(p-1)$ with $e_1^2=3e_2$ (these are the $(X-s_0)^3-b_0$), fewer; and $X\mapsto\lambda X$ preserves both conditions and multiplies $e_3$, the norm of a root, by $\lambda^3$, so both classes occur. For $\Qp(\sqrt{p\eta})\oplus\Q_{p^2}(\sqrt{p\gamma})$: choose $x_2\in\F_{p^2}\smallsetminus\Fp$ with norm in the wanted class (each fibre of the norm has $p+1>2$ elements, at most two of them in $\Fp$), then $x_1\in\Fp^\times$ in the wanted class and not a root of $x_1^2-\mathrm{Tr}(x_2)x_1+\mathrm{Tr}(x_2)^2-3\,\mathrm N(x_2)$, which is $e_1^2-3e_2$: there are at least $(p-1)/2-2\ge1$ choices. For $\bigoplus_{i=1}^3\Qp(\sqrt{p\eta_i})$: choose $x_1\ne x_2$ in $\Fp^\times$ in the classes of $\eta_1,\eta_2$, then $x_3$ in the class of $\eta_3$, different from $x_1,x_2$ and not a root of the monic quadratic $e_1^2-3e_2$ in $x_3$: $(p-1)/2-4\ge1$ choices for $p\ge11$.
\emph{$21^4$}, $p\ge173$. \Cref{prop:quartic} gives $t$ for each type of $U$, and \cref{lem:chartT} with $w=t-2$, $d=w+2+p$ and $\beta=-p\eta/(3w)$ gives $\Qp(\sqrt{p\eta})\oplus U$.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:large}
Let $p\ge10831$. Every sextic étale algebra over $\Qp$ is the fibre algebra $L_b$ of an admissible point $b\in\Qp^3$.
\end{corollary}

\begin{proof}
For $p$ odd, $\Qp^\times/\Qp^{\times2}$ consists of the square class, the non-square unit class, and two classes of odd valuation. Apply \cref{thm:sq,thm:nsq,thm:odd}.
\end{proof}

\section{The remaining places, and the proof of \texorpdfstring{\cref{thm:local}}{Theorem 1.3}}\label{sec:small}

The statements of this section other than \cref{lem:cubicK,lem:twinL0} are computations. Each asserts that explicitly listed rational points are admissible and have prescribed fibre algebras. At every prime $p$ the fibre algebra of a listed point is identified from its polynomial alone, by factoring the polynomial over $\Qp$ and reading off invariants of the field of each factor. At $p\ge11$ these are the ramification index, the residue degree and the class of the unit $\eta$ of \cref{lem:labels}~(a) up to the equivalence of \cref{lem:labels}~(b), which determine a tame field; at $2$, $3$, $5$ and $7$ the field of each factor is compared with a list of the extensions of $\Qp$ of degree at most $6$. The comparison is exact: each factor over $\Qp$ is computed to a precision beyond the bound of Krasner's lemma and replaced by an integer polynomial defining the same field, and two fields of degree $n$ are isomorphic exactly when their tensor product over $\Qp$ has a field factor of degree $n$, which is read from the degrees of the $p$-adic factors of an exact resultant. Such a list, of pairwise non-isomorphic fields, is complete as soon as, for every pair $(e,f)$ with $ef\le6$, the totally ramified extensions of degree $e$ of $\Q_{p^f}$ that it provides satisfy Serre's mass formula \cite[Thm.~2]{Serre78}: if $\mathcal S_e$ is a set of representatives of the isomorphism classes of totally ramified extensions of degree $e$ of a $p$-adic field $K$ with residue field of order $q$, then
\[
\sum_{L\in\mathcal S_e}\frac1{w(L)\,q^{c(L)-e+1}}=1,
\]
where $w(L)$ is the number of automorphisms of $L$ over $K$ and $c(L)$ is the exponent of the discriminant of $L/K$. A field of the list with ramification index $e$, residue degree $f$ and discriminant exponent $c$ over $\Qp$ is totally ramified of degree $e$ over $K=\Q_{p^f}$, with $c(L)=c/f$, and its conjugates under $\Gal(K/\Qp)$ are $f\,w(L)/\#\Aut_{\Qp}(L)$ classes over $K$; so for $K=\Q_{p^f}$ the formula reads $\sum ef/(\#\Aut_{\Qp}(L)\,q^{c/f-e+1})=e$, the sum over the fields of the list with these $e$ and $f$. The points and the identifications are in \cite{Record}.

\subsection{The real place}

\begin{proposition}\label{prop:real}
The four sextic étale algebras over $\R$ are fibre algebras at rational admissible points:
\begin{itemize}
\item $\R^6$ at $\big(\tfrac12,\ -\tfrac12,\ -1\big)$;
\item $\R^2\oplus\C^2$ at $\big(-4,\ -3,\ -4\big)$;
\item $\R^4\oplus\C$ at $\big(-4,\ -4,\ -4\big)$;
\item $\C^3$ at $\big(-2,\ -3,\ 4\big)$.
\end{itemize}
\end{proposition}

\begin{proof}[Computation]
At each point $ABE\Delta\ne0$, $\disc_xg_b\ne0$, and the number of real roots of $g_b$, counted by Sturm sequences, is $6$, $2$, $4$ and $0$ respectively.
\end{proof}

\subsection{The primes \texorpdfstring{$2$, $5$ and $7$}{2, 5 and 7}}

\begin{proposition}\label{prop:257}
For $p=2$, $5$, $7$, every sextic étale algebra over $\Qp$ is a fibre algebra at a rational admissible point. There are $660$, $92$ and $80$ such algebras.
\end{proposition}

\begin{proof}[Computation]
The lists of extensions of degree at most $6$ of $\Q_2$, $\Q_5$, $\Q_7$ are complete by the mass formula; for $\Q_2$ they contain $1,7,2,59,2,47$ fields of degree $1,\dots,6$ \cite[Table~1.1]{JR06}. The listed points are admissible, and their fibre algebras exhaust the list of sextic algebras.
\end{proof}

\begin{table}[ht]
\caption{The cases of \cref{prop:cert}: the pairs $(p,L)$ with $p\ge11$ below the thresholds in the statements of \cref{thm:sq,thm:nsq,thm:odd}, by the discriminant class of $L$ and the class of its inertia generator $\sigma$.}\label{tab:cells}
\centering
\begin{tabular}{lll}
\toprule
discriminant class & $\sigma$ & primes\\
\midrule
square or non-square unit & $1$ & $11\le p<10831$\\
square or non-square unit & $2A$ & $11\le p<2297$\\
non-square unit & $3A$ & $11\le p<1373$\\
non-square unit & $3B$ & $11\le p<227$\\
odd valuation & $21^4$ & $11\le p<173$\\
odd valuation & $41^2$ & $p=11,13$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The primes \texorpdfstring{$p\ge11$}{p >= 11} below the thresholds}

\begin{proposition}\label{prop:cert}
Let $p\ge11$ and let $L$ be a sextic étale algebra over $\Qp$ such that $(p,L)$ is one of the cases of \cref{tab:cells}. Then $L$ is a fibre algebra at a rational admissible point.
\end{proposition}

\begin{proof}[Computation]
At each $p$ the list of the sextic algebras in the discriminant classes concerned is built from explicit models of the tame fields of \cref{lem:labels}, one for each class of uniformisers, and its length is checked against the number of orbits under $S_6$ of the pairs $(\sigma,\tau)$ of \cref{subsec:types} with the parities of these classes. For each pair $(p,L)$ of \cref{tab:cells} a rational admissible point is listed whose fibre algebra is $L$.
\end{proof}

\subsection{The prime \texorpdfstring{$3$}{3}}

\begin{proposition}\label{prop:three}
There are $212$ sextic étale algebras over $\Q_3$. All of them except the field
\[
L_0=\Q_3[x]/(x^6+57x^5+66x^4+73x^3+33x^2+33x+14)
\]
are fibre algebras at rational admissible points. The field $L_0$ has ramification index $3$, residue degree $2$, discriminant exponent $8$ and discriminant in $-1\cdot\Q_3^{\times2}$; it is not Galois over $\Q_3$, and its Galois closure $\widetilde L_0$ has degree $18$ over $\Q_3$, with ramification index $3$ and residue degree $6$.
\end{proposition}

\begin{proof}[Computation]
As for \cref{prop:257}, except that the fibre algebras at the listed points exhaust the list of sextic algebras other than $L_0$; over $\Q_3$ the complete list contains $1,3,10,5,2,75$ fields of degree $1,\dots,6$ \cite[Table~1.1]{JR06}. The invariants of $L_0$ are computed from the polynomial. The algebra $L_0\otimes_{\Q_3}L_0$ has components of degrees $6,6,6,18$, so the stabiliser of a root has orbits of sizes $1,1,1,3$; among the transitive groups of degree $6$ only $C_3\times S_3$ does, so $\widetilde L_0$ is the component of degree $18$, whose invariants are computed in the same way.
\end{proof}

We now identify the twin of $L_0$. For this we need one fact about cubic fields over $\Q_3$.

\begin{lemma}\label{lem:cubicK}
There is exactly one cubic field $L_1$ over $\Q_3$, up to isomorphism, with discriminant in $-1\cdot\Q_3^{\times2}$. It is not Galois over $\Q_3$, and it is ramified; for example $L_1\cong\Q_3[x]/(x^3+42x^2+69)$.
\end{lemma}

\begin{proof}
A cyclic cubic field has square discriminant, and $-1$ is not a square in $\Q_3$; so such a field $K$ is not Galois, and its Galois closure $M$ has group $S_3$ and contains $\Q_9=\Q_3(\sqrt{-1})$, the quadratic field of the discriminant. Then $M/\Q_9$ is cyclic of degree $3$, and the non-trivial element of $\Gal(\Q_9/\Q_3)$, the Frobenius $\phi$, acts on $\Gal(M/\Q_9)$ by inversion. By local class field theory $M$ corresponds to a surjective character $\chi\colon\Q_9^\times/\Q_9^{\times3}\to\Z/3$ with $\chi\circ\phi=-\chi$. Since $\Q_9$ is unramified over $\Q_3$ and contains no primitive cube root of unity, $\Q_9^\times/\Q_9^{\times3}\cong\langle3\rangle/\langle3\rangle^3\times U^1/(U^1)^3$, where $U^1=1+3\Z_9$, and $(U^1)^3=1+9\Z_9$; so $U^1/(U^1)^3\cong\F_9$ through $1+3y\mapsto\bar y$, and $\phi$ acts trivially on the first factor and as $y\mapsto y^3$ on $\F_9$. The eigenspaces of $\phi$ on $\F_9$ are $\F_3$ (eigenvalue $1$) and the line of elements of trace zero (eigenvalue $-1$). A character with $\chi\circ\phi=-\chi$ vanishes on the eigenvalue-$1$ part, so it is $\varrho$ or $-\varrho$, where $\varrho$ is a non-zero character that vanishes on $\langle3\rangle$ and on $\F_3$. These two have the same kernel, so $M$ is unique, and it is ramified since $\varrho$ is non-trivial on units. Conversely, the field cut out by $\varrho$ is Galois over $\Q_3$ with group $S_3$, and its cubic subfields have discriminant in $-1\cdot\Q_3^{\times2}$. So $K$ is one of the three conjugate cubic subfields of $M$, all isomorphic. The polynomial $x^3+42x^2+69$ is Eisenstein at $3$ and has discriminant $-3^4\cdot254035$, which lies in $-1\cdot\Q_3^{\times2}$ since $254035\equiv1\bmod3$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:twinL0}
$L_0^\theta\cong\Q_{27}\oplus L_1$, where $\Q_{27}$ is the unramified cubic extension of $\Q_3$ and $L_1$ is the field of \cref{lem:cubicK}.
\end{lemma}

\begin{proof}
Let $G=\Gal(\widetilde L_0/\Q_3)$ and $H=\Gal(\widetilde L_0/L_0)$. By \cref{prop:three}, $|G|=18$, the inertia group $I$ has order $3$, $G/I$ is cyclic of order $6$, $|H|=3$, and $H$ is not normal; as $L_0$ and $\widetilde L_0$ have the same ramification index, $H\cap I=1$. Let $P\supset I$ be the Sylow $3$-subgroup, of order $9$ and abelian, and let $\iota\in G$ be an involution. It acts trivially on $P/I$, because $G/I$ is abelian. If it acted trivially on $I$, it would act trivially on $P$ (an automorphism of order at most $2$ of $P$ that is trivial on $I$ and on $P/I$ has the form $x\mapsto x\,h(x)$ with $h\colon P\to I$ a homomorphism, and its square is $x\mapsto x\,h(x)^2$, so $h=1$); then $G=P\times\langle\iota\rangle$ would be abelian and $H$ normal. So $\iota$ inverts $I$, $P=I\times Z$ with $Z$ the centraliser of $\iota$ in $P$, of order $3$ and central in $G$, and $G=Z\times(I\rtimes\langle\iota\rangle)\cong C_3\times S_3$. Since $H\cap I=1$ and $H$ is not normal, $H\ne I,Z$.
Let $\varphi\colon G\to S_6$ be the action of $G$ on $G/H$, which is faithful and transitive, and corresponds to $L_0$. The subgroups of $S_6$ isomorphic to $C_3\times S_3$ form two conjugacy classes. Indeed their Sylow $3$-subgroup is conjugate to $P_0=\langle(123),(456)\rangle$, with normaliser $S_3\wr C_2$, and the involutions of $S_3\wr C_2$ that centralise one subgroup of order $3$ of $P_0$ and invert another are the six transpositions, which give the intransitive groups $\Sym\{1,2,3\}\times\Alt\{4,5,6\}$ and $\Alt\{1,2,3\}\times\Sym\{4,5,6\}$, and the six involutions of cycle type $2^3$ that exchange the two orbits of $P_0$, which give two conjugate transitive groups containing no transposition. As $\theta$ exchanges transpositions with involutions of type $2^3$, it exchanges the two classes. So $\theta\circ\varphi(G)$ is conjugate to $\Sym(B_1)\times\Alt(B_2)$ with $|B_1|=|B_2|=3$, and $L_0^\theta$ is the sum of the fixed fields of the stabilisers of a point of $B_2$ and of a point of $B_1$.
The stabiliser of a point of $B_2$ is $\Sym(B_1)\times1$, normal of index $3$ with cyclic quotient. Since $G^{\mathrm{ab}}\cong C_6$, $G$ has exactly one such subgroup, and it contains the commutator subgroup $I$; so its fixed field is unramified of degree $3$, namely $\Q_{27}$. The stabiliser of a point of $B_1$ has order $6$ and is not normal; its fixed field $K'$ is a cubic field whose Galois closure is the fixed field $M$ of the core $1\times\Alt(B_2)$, the centre of $\Sym(B_1)\times\Alt(B_2)$, which is the image of $Z$. Then $\Gal(M/\Q_3)\cong G/Z\cong S_3$, and $M$ has ramification index $3$, as $I\cap Z=1$; so the quadratic subfield of $M$, the fixed field of $IZ/Z$, is unramified, that is $\Q_3(\sqrt{-1})$, and $\disc K'\in-1\cdot\Q_3^{\times2}$. By \cref{lem:cubicK}, $K'\cong L_1$.
\end{proof}

\begin{proposition}\label{prop:twinfibre}
At the admissible point $\big(-\tfrac13,\ 169,\ \tfrac{8576}{27947752083}\big)$ the fibre algebra over $\Q_3$ is $\Q_{27}\oplus L_1$. Hence $L_0$ is the twin of a fibre algebra.
\end{proposition}

\begin{proof}[Computation]
The fibre polynomial is, over $\Q_3$, the product of two irreducible cubics, one defining $\Q_{27}$ and one with discriminant in $-1\cdot\Q_3^{\times2}$, which defines $L_1$ by \cref{lem:cubicK}. The last sentence is \cref{lem:twinL0}, as $(L^\theta)^\theta\cong L$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:local}}{Theorem 1.3}}

(a) At the real place, and at $2$, $5$, $7$, this is \cref{prop:real,prop:257}. Let $p\ge11$ and let $L$ be a sextic étale algebra over $\Qp$; its discriminant class is the square class, the non-square unit class, or one of the two classes of odd valuation. \Cref{thm:sq}, \cref{thm:nsq} and \cref{thm:odd} treat these three cases at every $p$ from the threshold that they give for the class of the inertia generator of $L$ (\cref{tab:plan}); in particular they treat every $L$ if $p\ge10831$ (\cref{cor:large}). The pairs $(p,L)$ below these thresholds are the cases of \cref{tab:cells}, and \cref{prop:cert} treats them. So $L\cong L_b$ for an admissible $b\in\Qp^3$.
(b) By \cref{prop:three}, every sextic étale algebra over $\Q_3$ other than $L_0$ is a fibre algebra at an admissible point, and by \cref{prop:twinfibre}, $L_0$ is the twin of one.

\section{Points on homogeneous spaces: proof of \texorpdfstring{\cref{thm:hasse}}{Theorem 1.4}}\label{sec:hasse}

This section uses only the notation of \cref{sec:forms} up to \cref{def:Fn}. We show that the existence of a point on a homogeneous space with stabiliser $A_6$ is a lifting problem for a homomorphism $\Gamma_k\to C_2\times C_2$, and that over a number field the lifting problem can be solved inside a Sylow $2$-subgroup of $\Aut(A_6)$, by a cohomological computation with a cyclic module of order $8$ and its submodule of order $4$, unless a complex conjugation is mapped to $[M_{10}]$.

\subsection{The reduction to a lifting problem}
Let $k$ be a field of characteristic $0$ and $Y$ a homogeneous space of $\SL_{m,k}$, with $\SL_m$ acting on the right (on $\SL_m/F$, for a finite subgroup $F$, by $gF\cdot h=h^{-1}gF$), whose geometric stabiliser is isomorphic to a finite group $G$ with trivial centre. Choose $x\in Y(\kbar)$, let $G_x\cong G$ be its stabiliser in $\SL_m(\kbar)$, and for $\gamma\in\Gamma_k$ choose $a_\gamma\in\SL_m(\kbar)$, locally constant in $\gamma$, with $\gamma x=x\,a_\gamma$. Then $f_\gamma(h)=a_\gamma\,\gamma(h)\,a_\gamma^{-1}$ is an automorphism of $G_x$, and
\[
f_\gamma\circ f_\delta=\mathrm{int}(g_{\gamma,\delta})\circ f_{\gamma\delta},\qquad g_{\gamma,\delta}=a_\gamma\,\gamma(a_\delta)\,a_{\gamma\delta}^{-1}\in G_x .
\]
So $\kappa_Y(\gamma)=f_\gamma\bmod\mathrm{Inn}(G_x)$ is a continuous homomorphism $\Gamma_k\to\Out(G_x)$. Replacing $a_\gamma$ by $h_\gamma a_\gamma$ with $h_\gamma\in G_x$ changes $f_\gamma$ by an inner automorphism, and changing $x$ conjugates everything; when $\Out(G)$ is abelian, as for $G=A_6$, the resulting homomorphism $\kappa_Y\colon\Gamma_k\to\Out(G)$ does not depend on any choice. We call it the \emph{outer action} of $Y$.

\begin{lemma}\label{lem:springer}
In this setting, $Y(k)\ne\emptyset$ if and only if $\kappa_Y$ lifts to a continuous homomorphism $\Gamma_k\to\Aut(G_x)$. For an extension $k'$ of $k$, the outer action of $Y_{k'}$ is the restriction of $\kappa_Y$ to~$\Gamma_{k'}$.
\end{lemma}

This is a case of Springer's theory of non-abelian $H^2$ \cite[Prop.~1.17 and Prop.~1.27]{Springer66}. The direct argument is short; for the existence of a point it is that of the proof of \cite[Cor.~4.11(i)]{HW24}.

\begin{proof}
If $\psi\colon\Gamma_k\to\Aut(G_x)$ is a continuous lift of $\kappa_Y$, write $\psi(\gamma)=\mathrm{int}(h_\gamma)\circ f_\gamma$ with $h_\gamma\in G_x$ locally constant, and replace $a_\gamma$ by $h_\gamma a_\gamma$; this keeps $\gamma x=x\,a_\gamma$. Now $f_\gamma=\psi(\gamma)$ is a homomorphism in $\gamma$, so $\mathrm{int}(g_{\gamma,\delta})$ is trivial on $G_x$ and $g_{\gamma,\delta}$ lies in the centre of $G_x$, which is trivial. Thus $(a_\gamma)$ is a $1$-cocycle with values in $\SL_m(\kbar)$. Since $H^1(k,\SL_m)=1$, $a_\gamma=e^{-1}\gamma(e)$ for some $e\in\SL_m(\kbar)$, and $y=x\,e^{-1}$ satisfies $\gamma y=x\,a_\gamma\gamma(e)^{-1}=y$, so $y\in Y(k)$. Conversely, for $y\in Y(k)$ take $x=y$ and $a_\gamma=1$; then $f_\gamma$ is the Galois action on $G_y$, a homomorphism lifting $\kappa_Y$. For $k'\supseteq k$ the same $x$ and the same $a_\gamma$, $\gamma\in\Gamma_{k'}$, compute the outer action of $Y_{k'}$.
\end{proof}

\subsection{A Sylow \texorpdfstring{$2$}{2}-subgroup of \texorpdfstring{$\Aut(A_6)$}{Aut(A6)}}
Let $\mathfrak g$ be a generator of $\F_9^\times$. The maps $t\mapsto\mathfrak g^jt^u$ of $\mathbb P^1(\F_9)$, for $j\in\Z/8$ and $u\in(\Z/8)^\times$, form a subgroup $\Pi$ of $\PGaL_2(\F_9)$: the composite of $t\mapsto\mathfrak g^jt^u$ after $t\mapsto\mathfrak g^{j'}t^{u'}$ is $t\mapsto\mathfrak g^{j+uj'}t^{uu'}$, since $u\in\{\pm1,\pm3\}$ and $t\mapsto t^3$ is the Frobenius of $\F_9$. So
\[
\Pi\cong\Z/8\rtimes(\Z/8)^\times,\qquad (j,u)(j',u')=(j+uj',uu'),
\]
of order $32=1440/45$: a Sylow $2$-subgroup of $\Aut(A_6)$. The elements with $u=\pm1$ are the classes of the matrices $\mathrm{diag}(\mathfrak g^j,1)$ and $\left(\begin{smallmatrix}0&\mathfrak g^j\\1&0\end{smallmatrix}\right)$, whose determinants $\mathfrak g^j$ and $-\mathfrak g^j$ are squares in $\F_9$ exactly when $j$ is even, as $-1=\mathfrak g^4$; so $\Pi\cap A_6=\Pi\cap\PSL_2(\F_9)=\{(j,\pm1):j\text{ even}\}$, a dihedral group of order $8$. The element $(0,3)$ is the Frobenius, which lies in $\mathrm{P\Sigma L}_2(\F_9)\cong S_6$. Write $\nu\colon(\Z/8)^\times\to\Z/2$ for the homomorphism with kernel $\{\pm1\}$, and identify $\Out(A_6)$ with $\F_2^2$ so that $(1,0)=[\PGL_2(\F_9)]$, $(0,1)=[S_6]$ and $(1,1)=[M_{10}]$. Then the composite $\Pi\to\Aut(A_6)\to\Out(A_6)$ is
\begin{equation}\label{eq:Pimap}
(j,u)\longmapsto(j\bmod2,\ \nu(u)).
\end{equation}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:involutions}
The involutions of $\Pi$ are $(j,-1)$ for all $j$, $(4,1)$, $(j,5)$ for $j\in\{0,4\}$, and $(j,3)$ for $j$ even. Their images in $\Out(A_6)$ are: trivial for $5$ of them, $[S_6]$ for $6$, $[\PGL_2(\F_9)]$ for $4$, and $[M_{10}]$ for none. Consequently $\Aut(A_6)$ has involutions over $[S_6]$ and over $[\PGL_2(\F_9)]$, and none over $[M_{10}]$.
\end{lemma}

\begin{proof}
$(j,u)^2=((1+u)j,u^2)$, which is trivial exactly in the listed cases; their images are read off \eqref{eq:Pimap}. Every involution of $\Aut(A_6)$ is conjugate into $\Pi$ by Sylow's theorem, and conjugation preserves the cosets of $A_6$, as $\Out(A_6)$ is abelian.
\end{proof}

\subsection{Lifting into \texorpdfstring{$\Pi$}{Pi}}
From now on write a homomorphism $\kappa\colon\Gamma_k\to\Out(A_6)=\F_2^2$ as $\kappa=(\chi_a,\chi_n)$ with $a,n\in k^\times$, reading characters additively in $H^1(k,\Z/2)$, so that $\chi_n$ is the map $\epsilon_n$ of \cref{def:Fn}. For a continuous homomorphism $u\colon\Gamma_k\to(\Z/8)^\times$ let $M_u$ be $\Z/8$ with $\Gamma_k$ acting through $u$. A continuous homomorphism $\Gamma_k\to\Pi$ is the same as a pair $(c,u)$ with $u$ a homomorphism and $c$ a $1$-cocycle with values in $M_u$, through $\gamma\mapsto(c(\gamma),u(\gamma))$; by \eqref{eq:Pimap} it lifts $\kappa$ if and only if $c\bmod2=\chi_a$ and $\nu\circ u=\chi_n$. The homomorphisms $u$ with $\nu\circ u=\chi_n$ are $u=(-1)^{\omega}3^{\epsilon_n}$, with $\omega\in H^1(k,\Z/2)$ arbitrary. For such $u$, $2M_u\cong\Z/4$ with $\Gamma_k$ acting through $(-1)^{\omega+\epsilon_n}$, since $3\equiv-1\bmod4$, and the class $\chi_a$ lifts to $H^1(k,M_u)$ if and only if $\delta(\chi_a)=0$, where $\delta\colon H^1(k,\Z/2)\to H^2(k,2M_u)$ is the connecting map of $0\to2M_u\to M_u\to\Z/2\to0$. We shall choose $\omega=\chi_{-\lambda}+\chi_n$ for a suitable $\lambda\in k^\times$; then $2M_u$ is $\Z/4$ with $\Gamma_k$ acting through $\chi_{-\lambda}$.

\begin{lemma}\label{lem:padic}
Let $k$ be a finite extension of $\Q_p$, let $\lambda\in k^\times$ be a non-square, $n\in k^\times$, and $u=(-1)^{\chi_{-\lambda}+\chi_n}3^{\epsilon_n}$. Then $\delta(\chi_a)=0$ if and only if the Hilbert symbol $(a,\lambda)$ is $1$.
\end{lemma}

\begin{proof}
Put $M=2M_u$, which is $\Z/4$ with $\Gamma_k$ acting through $\chi_{-\lambda}$. Its dual $M^\vee=\Hom(M,\mu_4)$ is $\Z/4$ with $\Gamma_k$ acting through $\chi_{-\lambda}\chi_{-1}=\chi_\lambda$, which is non-trivial; so $H^0(k,M^\vee)=\{0,2\}$. By local duality \cite[Ch.~I, Cor.~2.3]{Milne06}, $H^2(k,M)\cong H^0(k,M^\vee)^\vee\cong\Z/2$, and the reduction $H^2(k,M)\to H^2(k,M/2M)$ is dual to the map $H^0(k,\mu_2)\to H^0(k,M^\vee)$ induced by $M\to M/2M\cong\Z/2$, which sends the non-zero element to $2$; so the reduction is an isomorphism. By naturality of connecting maps for the map of extensions from $0\to2M_u\to M_u\to\Z/2\to0$ to $0\to2M_u/4M_u\to M_u/4M_u\to\Z/2\to0$, the reduction of $\delta(\chi_a)$ is the obstruction to lifting $\chi_a$ to a cocycle with values in $M_u/4M_u$, which is $\Z/4$ with $\Gamma_k$ acting through $\chi_{-\lambda}$. Such a cocycle is a homomorphism to the dihedral group $\Z/4\rtimes\Z/2$ with second coordinate $\chi_{-\lambda}$, so the obstruction is that to lifting $(\chi_a,\chi_{-\lambda})\colon\Gamma_k\to\F_2^2$ along $\Z/4\rtimes\Z/2\to\F_2^2$, $(i,e)\mapsto(i\bmod2,e)$. The class of this central extension in $H^2(\F_2^2,\F_2)$ is the quadratic form $X^2+XY$ (a lift of $(1,0)$ has order $4$, lifts of $(0,1)$ and $(1,1)$ are involutions), so the obstruction is $\chi_a\cup\chi_a+\chi_a\cup\chi_{-\lambda}=(a,-1)+(a,-\lambda)=(a,\lambda)$ in $\mathrm{Br}(k)[2]$, the cup product of two quadratic characters being their Hilbert symbol \cite[Ch.~XIV]{SerreLF}.
\end{proof}

\begin{lemma}\label{lem:unram}
Let $k$ be a finite extension of $\Q_p$ and $u\colon\Gamma_k\to(\Z/8)^\times$ an unramified homomorphism. Every unramified class in $H^1(k,\Z/2)$ lifts to $H^1(k,M_u)$.
\end{lemma}

\begin{proof}
$M_u$ is a module for $\Gamma_k/I_k\cong\widehat\Z$, which has cohomological dimension $1$; so $H^1(\widehat\Z,M_u)\to H^1(\widehat\Z,\Z/2)$ is onto, and we inflate.
\end{proof}

\begin{lemma}\label{lem:real}
Let $k=\R$, with complex conjugation $\iota$, and $u\colon\Gamma_\R\to(\Z/8)^\times$ a homomorphism. A class $\chi\in H^1(\R,\Z/2)$ lifts to $H^1(\R,M_u)$ if and only if $\chi(\iota)=0$ or $u(\iota)=-1$. Consequently a homomorphism $\Gamma_\R\to\Out(A_6)$ lifts to $\Gamma_\R\to\Pi$ if and only if it does not send $\iota$ to $[M_{10}]$.
\end{lemma}

\begin{proof}
A cocycle is determined by $j=c(\iota)\in\Z/8$ with $j+u(\iota)j=0$, that is, $(j,u(\iota))^2=1$ in $\Pi$; by \cref{lem:involutions} an odd $j$ occurs only with $u(\iota)=-1$. The second statement is \cref{lem:involutions} again.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:sha}
Let $k$ be a number field and $M$ the module $\Z/4$ with $\Gamma_k$ acting through a quadratic character. Then $\Sha^2(k,M)=0$.
\end{lemma}

\begin{proof}
By Poitou--Tate duality \cite[Ch.~I, Thm.~4.10(a)]{Milne06}, applied with $S$ the set of all places of $k$, $\Sha^2(k,M)$ is dual to $\Sha^1(k,M^\vee)$, and $M^\vee$ is again $\Z/4$ with $\Gamma_k$ acting through a quadratic character $\rho$. If $\rho$ is trivial, $\Sha^1(k,\Z/4)=0$ by Chebotarev's theorem \cite[Ch.~I, Example~4.11]{Milne06}. Otherwise let $K'$ be the quadratic field of $\rho$. A class in $\Sha^1(k,M^\vee)$ restricts into $\Sha^1(K',\Z/4)=0$, so it is inflated from $H^1(\Gal(K'/k),\Z/4)$; at a place $v$ of $k$ inert in $K'$ the decomposition group is all of $\Gal(K'/k)$, and the inflation $H^1(\Gal(K'/k),\Z/4)\to H^1(k_v,M^\vee)$ is injective, so the class vanishes.
\end{proof}

\begin{theorem}\label{thm:lift}
Let $k$ be a number field and $\kappa\colon\Gamma_k\to\Out(A_6)$ a homomorphism that maps no complex conjugation to $[M_{10}]$. Then $\kappa$ lifts to a homomorphism $\Gamma_k\to\Pi\subset\Aut(A_6)$.
\end{theorem}

\begin{proof}
Write $\kappa=(\chi_a,\chi_n)$. If $a$ is a square, $\kappa$ takes values in $\{1,[S_6]\}$ and lifts to $\gamma\mapsto(0,3)^{\epsilon_n(\gamma)}$. Otherwise let $K=k(\sqrt a)$ and let $S_0$ be the set of finite places of $k$ that lie over $2$ or ramify in $k(\sqrt a,\sqrt n)$. At $v\in S_0$ the norm group $N_{K_w/k_v}(K_w^\times)$ has index at most $2$ in $k_v^\times$ and contains $k_v^{\times2}$, which has index at least $4$; so it contains a non-square $N(z_v)$. By weak approximation in $K$ choose $z\in K^\times$ close to $z_v$ at one place $w$ above each $v\in S_0$, and close to $1$ at the other place above $v$ when $v$ splits in $K$, and put $\lambda=N_{K/k}(z)$: it is a norm from $K$, it is not a square at any $v\in S_0$ (non-squares form an open set), and it is positive at every real place where $a<0$. Let $\omega=\chi_{-\lambda}+\chi_n$ and $u=(-1)^\omega3^{\epsilon_n}$. We check $\delta_v(\chi_a)=0$ at every place $v$.
\begin{itemize}
\item $v$ finite, $\lambda$ not a square in $k_v$ (this includes every $v\in S_0$): $(a,\lambda)_v=1$ because $\lambda$ is a norm from $K$, and \cref{lem:padic} applies.
\item $v$ finite, $\lambda$ a square in $k_v$: then $v\notin S_0$, so $v$ is odd and $\chi_a$, $\chi_n$ are unramified at $v$; so is $\chi_{-\lambda}=\chi_{-1}$, hence $u$; apply \cref{lem:unram}.
\item $v$ real with $a<0$ at $v$: then $\chi_a(\iota)=1$, so $\kappa(\iota)\in\{[\PGL_2(\F_9)],[M_{10}]\}$, and the hypothesis gives $\kappa(\iota)=[\PGL_2(\F_9)]$, that is, $\chi_n(\iota)=0$. As $\lambda>0$ at $v$, $\chi_{-\lambda}(\iota)=1$, so $\omega(\iota)=1$ and $u(\iota)=-1$; apply \cref{lem:real}.
\item $v$ real with $a>0$, or $v$ complex: $\chi_a$ is trivial at $v$.
\end{itemize}
So $\delta(\chi_a)\in\Sha^2(k,2M_u)$, which is $0$ by \cref{lem:sha}. Hence $\chi_a$ lifts to a cocycle $c$ with values in $M_u$, and $\gamma\mapsto(c(\gamma),u(\gamma))$ lifts $\kappa$.
\end{proof}

\begin{proof}[Proof of \cref{thm:hasse}]
Let $Y$ be the homogeneous space. By \cref{lem:springer} over $k_v$, for a real place $v$ we have $Y(k_v)\ne\emptyset$ if and only if $\kappa_Y(\iota_v)$ lifts to an element of order dividing $2$ of $\Aut(A_6)$, that is, by \cref{lem:involutions}, if and only if $\kappa_Y(\iota_v)\ne[M_{10}]$. If this holds at every real place, \cref{thm:lift} lifts $\kappa_Y$, and \cref{lem:springer} over $k$ gives $Y(k)\ne\emptyset$. The converse is clear.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:real}
Let $k$ be a number field and $F$ a form of $A_6$ over $k$. Then the restriction map $H^1(k,F)\to\prod_{v\text{ real}}H^1(k_v,F)$ is onto.
\end{corollary}

\begin{proof}
Let $\psi\colon\Gamma_k\to\Aut(A_6)$ define $F$, and let $\kappa$ be its outer action. A complex conjugation $\iota$ satisfies $\psi(\iota)^2=1$, so $\kappa(\iota)\ne[M_{10}]$ by \cref{lem:involutions}, and \cref{thm:lift} gives a lift $\psi'\colon\Gamma_k\to\Pi$ of $\kappa$. Let $F'$ be the form defined by $\psi'$. As $\Gamma_k$ acts on $F'$ through the $2$-group $\psi'(\Gamma_k)$, the restriction map for $F'$ is onto by \cite[Thm.~4.1]{HNLA}. Since $F$ and $F'$ have the same outer action, $F$ is an inner form of $F'$ \cite[\S4.2]{HNLA}, and since $A_6$ has trivial centre the restriction map for $F$ is onto as well \cite[Lemma~4.2]{HNLA}. This is the argument of \cite[Prop.~4.4]{HNLA}, with \cref{thm:lift} in place of a section of $\Aut(A_6)\to\Out(A_6)$, which does not exist.
\end{proof}

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code. The author chooses the problems and prioritizes the work. Separate AI agents checked each result, and a second program confirmed the computations the proofs use, with any exceptions listed in the public deposit. The system also searched the literature and checked the citations against reliable sources. The author read the paper, reran the computations from the deposit and takes full responsibility for all of the paper's contents.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, are deposited at Zenodo~\cite{Record}.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}